\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Nor}{\mathcal{N}}
\newcommand{\KL}{\mathrm{KL}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\Dhid}{D^{\mathrm{hid}}_\varepsilon}
\newcommand{\Dvis}{D^{\mathrm{vis}}_\varepsilon}
\newcommand{\Leaves}{\mathcal{L}}
\newcommand{\opn}[1]{\lVert #1\rVert}
\newcommand{\fro}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\nuc}[1]{\lVert #1\rVert_{*}}

\crefname{lemma}{Lemma}{Lemmas}
\crefname{theorem}{Theorem}{Theorems}
\crefname{remark}{Remark}{Remarks}
\crefname{definition}{Definition}{Definitions}

\begin{document}

\title[Hidden random schedules and masked decoding depth]{Hidden random schedules and the depth of parallel masked decoding on critical Gaussian broadcast trees}
\author{Kunal Tyagi}

\begin{abstract}
A parallel sampler fills a batch of coordinates in each round, drawing each coordinate independently from its exact conditional law given the coordinates already produced. We study how many rounds are needed for the leaf law of the Gaussian broadcast process on the complete $b$-ary tree of height $h$ with $n=b^h$ leaves, in the critical band $|\log(b\theta^2)|\le A/h$. Let $D_\varepsilon$ be the least number of rounds for which the forward Kullback--Leibler divergence from the target to the output law is at most $\varepsilon$. If the schedule of batches may be random and is not revealed, then $D_\varepsilon\asymp(n/\varepsilon)^{1/3}/h$ for $n^{-2}\le\varepsilon\le1$, with constants depending only on $b$ and $A$. The lower bound holds for all adaptive randomized policies; the matching schedule is drawn before sampling and uses the tree layout. If the schedule is deterministic or revealed, then $D_\varepsilon\asymp\sqrt{n/\varepsilon}/h^{3/2}$ for $1/(nh)\le\varepsilon\le1$. The lower bound for hidden schedules applies the method of mixtures to the posterior means of hidden ancestors. The upper bound combines a covariance bound along partially observed paths, an overlap bound for independent schedules, and a lemma that converts a chi-square bound into a bound on forward divergence. Simulations on trees with $2048$ and $4096$ leaves are reported.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Masked diffusion models and other any-order generative models produce a sequence in rounds \cite{AustinJHTB21,BenHamuGSNK25,ChenCongLi25}. In each round the sampler selects a set of positions and fills them independently, each from a conditional law given the positions filled before. Tokens filled in the same round lose their mutual dependence. The number of rounds is the sequential cost of sampling. How few rounds suffice for a given accuracy?

When the conditionals are exact and the schedule of batches is a deterministic function of the values generated so far, the forward divergence from the target to the output law equals the expected sum over rounds of the conditional total correlations of the batches. This identity is due to Ben-Hamu et al.\ \cite{BenHamuGSNK25}; see also \cite[Proposition~4]{WenLiangLu26}. Chen, Cong and Li \cite{ChenCongLi25} give an exact formula for the divergence averaged over a uniformly random partition of the positions into batches of prescribed sizes, and Lavenant and Zanella \cite{LavenantZanella25} bound the divergence in terms of the average batch size and optimize the batch sizes. Wen, Liang and Lu \cite{WenLiangLu26} applied the identity to broadcast processes on trees, a standard model of hierarchical data. They determined the optimal depth of deterministic value-adaptive rules below the reconstruction threshold and bounded it above the threshold. For the Gaussian tree at the threshold $b\rho^2=1$, where $\rho$ is the edge correlation, their lower and upper bounds differ by a factor $h^2$ \cite[Theorem~7(ii)]{WenLiangLu26}. Their lower bounds concern deterministic rules, and they leave randomized rules open \cite[Section~7]{WenLiangLu26}.

A randomized rule draws a seed. A user who sees only the generated tokens receives the mixture of the output laws of the individual seeds, and the divergence of the mixture can be much smaller than the average divergence of its components. Li, Jin and Wei \cite{LiJinWei26} construct targets on which a randomized rule beats every deterministic adaptive rule with the same number of rounds. Wu \cite{Wu26} shows that the two criteria have different round complexities on balanced binary strings. Neither paper treats trees.

This paper settles both criteria for the Gaussian broadcast tree in a critical band around the threshold.

\subsection{Model and main results}
Let $b\ge2$ and $h\ge1$ be integers and let $T$ be the complete $b$-ary rooted tree of height $h$, with leaf set $\Leaves$ of size $n=b^h$. Put a standard normal variable at the root. Along each edge, the child equals $\theta$ times its parent plus $\sqrt{1-\theta^2}$ times a fresh independent standard normal variable, where $0<\theta<1$. The target $P$ is the joint law of the leaf variables $Y=(Y_i)_{i\in\Leaves}$; the internal variables are not observed. We work in the critical band
\begin{equation}\label{eq:band}
|\log(b\theta^2)|\le A/h ,
\end{equation}
which contains the Kesten--Stigum point $b\theta^2=1$ \cite{KestenStigum66,EvansKPS00}.

A round sampler with cap $D$ (\cref{def:sampler}) draws a seed and then runs at most $D$ rounds. In each round it chooses a nonempty batch of leaves not yet generated, as a function of the seed and of the positions and values generated so far, and draws the batch from the product of the exact one-coordinate conditional laws of the target given the values generated so far. No coordinate is revised. Let $Q$ be the law of the output after integrating over the seed. Let $\Dhid$ be the least cap $D$ for which some such sampler has $\KL(P\|Q)\le\varepsilon$, and let $\Dvis$ be the same quantity when the sampler must be deterministic (\cref{def:depth}). The visible depth $\Dvis$ is the depth of \cite[Definition~2]{WenLiangLu26}. It is also the right quantity when the seed is revealed together with the output (\cref{rem:criteria}).

\begin{theorem}[Hidden schedules]\label{thm:intro-hidden}
Fix $b\ge2$ and $A\ge0$. There are constants $0<c<C$ and $h_0$, depending only on $b$ and $A$, such that for all $h\ge h_0$, all $\theta$ satisfying \eqref{eq:band} and all $\varepsilon$ with $n^{-2}\le\varepsilon\le1$,
\[
c\,\frac{(n/\varepsilon)^{1/3}}{h}\ \le\ \Dhid\ \le\ C\,\frac{(n/\varepsilon)^{1/3}}{h}.
\]
The lower bound holds for every sampler with exact conditionals, including adaptive randomized ones. The upper bound is attained by a sampler whose schedule is drawn at random before sampling and does not depend on the generated values.
\end{theorem}

\begin{theorem}[Visible schedules]\label{thm:intro-visible}
Under the assumptions of \cref{thm:intro-hidden}, for all $\varepsilon$ with $1/(nh)\le\varepsilon\le1$,
\[
c\,\frac{\sqrt{n/\varepsilon}}{h^{3/2}}\ \le\ \Dvis\ \le\ C\,\frac{\sqrt{n/\varepsilon}}{h^{3/2}}.
\]
The lower bound holds for every deterministic value-adaptive sampler, even with arbitrary one-coordinate laws in place of the exact conditionals (\cref{thm:visible-lower}). The upper bound is attained by a fixed schedule with exact conditionals.
\end{theorem}

At a fixed accuracy, hiding the schedule lowers the depth from order $\sqrt n/h^{3/2}$ to order $n^{1/3}/h$, a factor of order $n^{1/6}/h^{1/2}$. Since the divergence averaged over seeds obeys the visible law (\cref{rem:criteria}), the gain comes entirely from the mixture. \Cref{sec:main} gives quantitative versions: if $D\le n/(K_0h)$ for a constant $K_0$, every sampler with exact conditionals and cap $D$ has $\KL(P\|Q)\ge cn/(D^3h^3)$, every deterministic sampler has $\KL(P\|Q)\ge cn/(D^2h^3)$, and both orders are attained.

\subsection{Scope}
The hidden schedule of \cref{thm:intro-hidden} is not a uniformly random order. It relabels the children of every vertex inside subtrees of about $h$ leaves at random, reveals digit-reversed prefixes of growing density in stages, and orders the leaves inside blocks of size about $M(1+ph)^{-7/6}$ at random, where $p$ is the density already revealed. It uses the tree. In simulations of the binary broadcast tree, Wen, Liang and Lu find that uniformly random batches need a number of rounds that grows about linearly in $n$, for the divergence averaged over seeds \cite[Section~6.4]{WenLiangLu26}. For masked decoding the theorem therefore says that hidden randomness added to a schedule that knows the layout lowers the depth exponent from $1/2$ to $1/3$ on this model. It does not say that the random unmasking orders used in practice achieve this. The model has Gaussian tokens, exact conditionals and a known tree, and the depth counts rounds, not the work inside a round.

\subsection{Methods}
\emph{Lower bound for hidden schedules.} Fix a height $j$ with $b^j$ of order $Dh$ and let $V$ be the vector of the $n/b^j$ ancestors at height $j$. Feed the generated values into the target's posterior mean of $V$. Under the sampler this is a martingale with conditionally Gaussian increments. Its predictable quadratic variation $W$ depends on the seed and on the path, but it is dominated by the target covariance $K$ of the final posterior mean, and its trace falls short of $\tr K$ by a definite amount on every path, because a product batch drops the positive covariances inside the batch. Integrating the exponential martingale $\exp(z^\top X-z^\top Wz/2)$ against an independent Gaussian vector $z$ gives an exponential moment bound for a quadratic form of the output alone, without knowledge of $W$. This is the method of mixtures of Robbins and Siegmund \cite{RobbinsSiegmund70}; see de la Pe\~na, Klass and Lai \cite{delaPenaKlassLai07} and its use for self-normalized bounds in linear bandits \cite{AbbasiYadkoriPS11}. The Gibbs variational inequality then gives $\KL(P\|Q)\ge cn/(D^3h^3)$.

\emph{Upper bound for hidden schedules.} For a fixed schedule the output is a centred Gaussian, and in whitened coordinates its covariance is $I+A_\omega$, with $A_\omega$ an explicit sum over pairs of leaves in a common batch. The second moment of the mixture is $\E\det(I-A_\omega A_\nu)^{-1/2}$ over two independent schedules, a formula of Cai, Ma and Wu \cite[Lemma~7]{CaiMaWu15}. We bound $\fro{\E A_\omega}^2$ by $Cn/M^3$, using an exact product formula for covariances along partially observed paths and the probability that two leaves share a round. We control the fluctuation of $\tr(A_\omega A_\nu)$ by bounded differences. A second moment bounds the divergence with the mixture in the first argument, so a last lemma (\cref{lem:reverse}) turns a chi-square bound for a mixture with doubled perturbations into a bound on the forward divergence.

\subsection{Relation to prior work}
The model, the depth measure and the cost identity are those of Wen, Liang and Lu \cite{WenLiangLu26}, who in turn credit the identity to Ben-Hamu et al.\ \cite{BenHamuGSNK25}. They write the conditional correlation of two leaves of a Gaussian tree as an exact product along the path \cite[Appendix~C.1]{WenLiangLu26} and bound the cost of a batch by its squared pair correlations \cite[Lemma~18]{WenLiangLu26}; our path estimate (\cref{lem:path}) starts from an equivalent product. Our staged schedules, sparse leaves first and denser leaves later, follow their multistage schedules \cite[Appendix~C.3]{WenLiangLu26}. The visible law of \cref{thm:intro-visible} sharpens \cite[Theorem~7(ii)]{WenLiangLu26}, which gives $c\min\{n,\sqrt{n/\varepsilon}/h^2\}\le\Dvis\le C\min\{n,\sqrt{n/\varepsilon}\}$ at $b\theta^2=1$ for $0<\varepsilon\le1/2$; our bounds close the gap and hold uniformly on the band \eqref{eq:band}. An earlier paper of Wen, Liang, Lu and Lin \cite{WenLiangLuLin26} studies the depth of deterministic adaptive rules for other families. The phenomenon that randomization can strictly beat deterministic adaptivity, and that the divergence of the mixture and the divergence averaged over seeds can have different round complexities, is due to Li, Jin and Wei \cite{LiJinWei26} and to Wu \cite{Wu26}, on other targets. Chen, Cong and Li \cite[Theorem~3.3]{ChenCongLi25} analyse uniformly random partitions through the divergence averaged over the partition, which bounds the divergence of the mixture from above. Wu and Cai \cite{WuCai26} give learning and sampling guarantees for masked diffusion models on mixtures of hidden Markov trees. Anari, Gao and Rubinstein \cite{AnariGaoRubinstein24} prove a lower bound of order $n^{1/3}$, up to logarithmic factors, on the parallel time of any sampler that makes polynomially many counting queries; their oracle and hard instance differ from ours, and we know of no link between the two exponents. The second-moment formula for Gaussian scale mixtures is \cite[Lemma~7]{CaiMaWu15}, and the method of mixtures goes back to \cite{RobbinsSiegmund70}.

We believe the following are new: the two-sided law of \cref{thm:intro-hidden}, in particular a lower bound for hidden adaptive randomized schedules with exact conditionals on a correlated source; the sharp visible law of \cref{thm:intro-visible} on the whole critical band; the covariance bound along partially observed paths with the factor $(1+pr)^{-2}$ (\cref{lem:path}); the overlap and concentration estimates for random schedules (\cref{lem:average,lem:concentration}); and the reversal lemma (\cref{lem:reverse}).

\subsection{Organization}
\Cref{sec:model} defines samplers and depths. \Cref{sec:main} states the quantitative results and derives \cref{thm:intro-hidden,thm:intro-visible}. \Cref{sec:gauss} collects Gaussian facts about the tree, including the path estimate. \Cref{sec:lower} proves both lower bounds, \cref{sec:visible-upper} the visible upper bound and \cref{sec:hidden-upper} the hidden upper bound. \Cref{sec:numerics} reports numerical experiments and \cref{sec:discussion} discusses limitations and open problems.

\section{Model and notation}\label{sec:model}

\subsection{The tree}
The height $\mathrm{ht}(v)$ of a vertex $v$ of $T$ is its distance to the leaves; leaves have height $0$ and the root $o$ has height $h$. For a vertex $v$ let $\Leaves_v$ be the set of leaves below $v$, so $|\Leaves_v|=b^{\mathrm{ht}(v)}$. A \emph{subtree of height $a$} is the subtree rooted at a vertex of height $a$. For leaves $i,l$ let $r(i,l)$ be the height of their lowest common ancestor, with $r(i,i)=0$, and write $J_{il}=b^{-r(i,l)}$. Let $d(u,w)$ be the graph distance; for leaves $d(i,l)=2r(i,l)$. We use repeatedly that $r$ is an ultrametric: $r(i,k)\le\max\{r(i,u),r(u,k)\}$. For a leaf $i$ and $1\le r\le h$ there are $(b-1)b^{r-1}$ leaves $l$ with $r(i,l)=r$; hence
\begin{equation}\label{eq:rowsumJ}
\sum_{l\in\Leaves}J_{il}\le 1+h .
\end{equation}

The broadcast process is $X=(X_v)_v$ with $X_o\sim\Nor(0,1)$ and $X_u=\theta X_v+\sqrt{1-\theta^2}\,\xi_u$ for each child $u$ of $v$, where the $\xi_u$ are independent standard normal variables. Every $X_v$ is standard normal and $\Cov(X_u,X_w)=\theta^{d(u,w)}$. The leaf vector $Y=(X_i)_{i\in\Leaves}$ has law $P=\Nor(0,\Sigma)$ with $\Sigma_{il}=\theta^{2r(i,l)}$.

For a set $U$ of vertices, conditional laws given $X_U$ are Gaussian. We always use the version given by the Gaussian regression formulas, which is defined for every value of $X_U$; conditional covariances given $X_U$ do not depend on the values, and we write them $\Cov(\cdot,\cdot\mid X_U)$. For a set $R$ of leaves we write $Y_R=X_R$.

\emph{Conventions.} Throughout, $b\ge2$ and $A\ge0$ are fixed and $\theta$ satisfies \eqref{eq:band}. The letters $c,C$ denote positive constants depending only on $b$ and $A$, whose values may change from line to line; numbered constants $C_1,C_2,\dots$, $K_0,K_1$ and $h_0$ also depend only on $b$ and $A$, and $h\ge h_0$ means that $h$ is large enough in terms of $b$ and $A$. Since $b\theta^2\le e^{A/h}$, for $h\ge h_0$ we have
\begin{equation}\label{eq:theta-small}
\theta^2\le 3/5,\qquad e^{-A}\le (b\theta^2)^r\le e^{A}\quad(|r|\le h),\qquad \theta^{2r}\le e^{A}b^{-r}\quad(0\le r\le h).
\end{equation}
Logarithms are natural and divergences are in nats. For matrices, $\opn{\cdot}$ is the operator norm, $\fro{\cdot}$ the Frobenius norm and $\nuc{\cdot}$ the nuclear norm (sum of singular values); $\preceq$ is the Loewner order. We write $\gamma=\Nor(0,I_n)$.

\subsection{Samplers and depth}

\begin{definition}[Round samplers]\label{def:sampler}
Let $D\ge1$. A \emph{round sampler with cap $D$} consists of a probability space $(\Omega,\mathcal A,\pi)$ for a seed $S$, measurable batch maps $\beta_1,\dots,\beta_D$, and probability kernels $\kappa_{t,i}$ on $\R$. A \emph{history} after $t$ rounds is $H_t=(B_1,Y_{B_1},\dots,B_t,Y_{B_t})$, and $R_t=B_1\cup\dots\cup B_t$, with $H_0$ empty and $R_0=\emptyset$. In round $t$ the batch is $B_t=\beta_t(S,H_{t-1})\subseteq\Leaves\setminus R_{t-1}$, and given $(S,H_{t-1})$ the values $Y_{B_t}$ are drawn from $\bigotimes_{i\in B_t}\kappa_{t,i}(\cdot\mid S,H_{t-1})$, independently of everything else. The cap requires $R_D=\Leaves$ for $\pi$-almost every seed and every history. Batches may be empty after all leaves have been generated. The sampler
\begin{itemize}
\item uses \emph{exact conditionals} if $\kappa_{t,i}(\cdot\mid s,H_{t-1})=P(Y_i\in\cdot\mid Y_{R_{t-1}})$ evaluated at the generated values;
\item is \emph{deterministic} if $\Omega$ is a single point, and \emph{non-adaptive} if $\beta_t$ depends on $(S,t)$ only, so that the schedule $(B_1,\dots,B_D)$ is a random variable drawn before sampling.
\end{itemize}
The \emph{output} is the vector $Y\in\R^{\Leaves}$ after round $D$. Its law is $Q$; its conditional law given $S=s$ is $Q_s$, so $Q=\int Q_s\,\pi(ds)$.
\end{definition}

\begin{definition}[Depths]\label{def:depth}
For $\varepsilon>0$ let $\Dhid$ be the least $D$ such that some round sampler with cap $D$ and exact conditionals has $\KL(P\|Q)\le\varepsilon$, and let $\Dvis$ be the least $D$ such that some deterministic round sampler with cap $D$ and exact conditionals has $\KL(P\|Q)\le\varepsilon$.
\end{definition}

\begin{remark}[The two criteria]\label{rem:criteria}
Revealing one coordinate per round is exact, so $\Dhid\le\Dvis\le n$. For every sampler, convexity of the divergence gives $\KL(P\|Q)\le\int\KL(P\|Q_s)\,\pi(ds)$. The right side is the divergence $\KL(\pi\otimes P\,\|\,\mathrm{law}(S,Y))$ seen by an observer who also sees the seed. It is at least $\inf_s\KL(P\|Q_s)$, and for $\pi$-almost every $s$ the law $Q_s$ is the output law of the deterministic sampler obtained by fixing the seed. Hence the least cap for which the seed-averaged divergence can be at most $\varepsilon$ is $\Dvis$, and \cref{thm:visible-lower} below also bounds the seed-averaged divergence of randomized samplers.
\end{remark}

\section{Main results}\label{sec:main}

\begin{theorem}[Hidden schedules, lower bound]\label{thm:hidden-lower}
There are $c>0$, $K_0$ and $h_0$ such that the following holds for $h\ge h_0$. If $D\ge1$ and $K_0Dh\le n$, then every round sampler with cap $D$ and exact conditionals satisfies
\[
\KL(P\|Q)\ \ge\ c\,\frac{n}{D^3h^3}.
\]
\end{theorem}

\begin{theorem}[Hidden schedules, upper bound]\label{thm:hidden-upper}
There are $C$, $K_1$ and $h_0$ such that for $h\ge h_0$ and every real $M\ge K_1n^{1/3}$ there is a non-adaptive round sampler with exact conditionals, with cap at most $CM/h$, whose output law satisfies
\[
\KL(P\|Q)\ \le\ C\,\frac{n}{M^3}.
\]
\end{theorem}

\begin{theorem}[Visible schedules, lower bound]\label{thm:visible-lower}
There are $c>0$, $K_0$ and $h_0$ such that the following holds for $h\ge h_0$. If $D\ge1$ and $K_0Dh\le n$, then every deterministic round sampler with cap $D$, with arbitrary kernels $\kappa_{t,i}$, satisfies
\[
\KL(P\|Q)\ \ge\ c\,\frac{n}{D^2h^3}.
\]
Consequently every round sampler with cap $D$ satisfies $\int\KL(P\|Q_s)\,\pi(ds)\ge cn/(D^2h^3)$.
\end{theorem}

\begin{theorem}[Visible schedules, upper bound]\label{thm:visible-upper}
There are $C$ and $h_0$ such that for $h\ge h_0$ and every real $M\ge\sqrt{n/h}$ there is a fixed schedule with at most $CM/h+C\log h$ rounds whose sampler with exact conditionals satisfies
\[
\KL(P\|Q)\ \le\ C\,\frac{n}{hM^2}.
\]
\end{theorem}

We use one $K_0$ and one $h_0$ for all four theorems.

\begin{proof}[Proof of \cref{thm:intro-hidden}]
Lower bound. Let a sampler with cap $D$ and exact conditionals have $\KL(P\|Q)\le\varepsilon$. If $K_0Dh>n$, then, since $\varepsilon\ge n^{-2}$,
\[
D>\frac{n}{K_0h}=\frac{(n/\varepsilon)^{1/3}}{K_0h}\,n^{2/3}\varepsilon^{1/3}\ge\frac{(n/\varepsilon)^{1/3}}{K_0h}.
\]
Otherwise \cref{thm:hidden-lower} gives $\varepsilon\ge cn/(D^3h^3)$, that is $D\ge c^{1/3}(n/\varepsilon)^{1/3}/h$.

Upper bound. Let $K\ge K_1$ be so large that $C/K^3\le1$, with $C$ from \cref{thm:hidden-upper}, and put $M=K(n/\varepsilon)^{1/3}\ge K_1n^{1/3}$. The sampler of \cref{thm:hidden-upper} has $\KL(P\|Q)\le Cn/M^3=C\varepsilon/K^3\le\varepsilon$ and cap at most $CK(n/\varepsilon)^{1/3}/h$.
\end{proof}

\begin{proof}[Proof of \cref{thm:intro-visible}]
Lower bound. If $K_0Dh>n$, then, since $\varepsilon\ge1/(nh)$,
\[
D>\frac{n}{K_0h}=\frac{\sqrt{n/\varepsilon}}{K_0h^{3/2}}\sqrt{nh\varepsilon}\ge\frac{\sqrt{n/\varepsilon}}{K_0h^{3/2}}.
\]
Otherwise \cref{thm:visible-lower} gives $\varepsilon\ge cn/(D^2h^3)$.

Upper bound. Let $K\ge1$ satisfy $C/K^2\le1$ and put $M=K\sqrt{n/(\varepsilon h)}\ge\sqrt{n/h}$. \Cref{thm:visible-upper} gives a fixed schedule with $\KL(P\|Q)\le C\varepsilon/K^2\le\varepsilon$ and at most $CK\sqrt{n/\varepsilon}/h^{3/2}+C\log h$ rounds. Since $\sqrt{n/\varepsilon}/h^{3/2}\ge b^{h/2}/h^{3/2}\ge\log h$ for $h\ge h_0$, this is at most $C'\sqrt{n/\varepsilon}/h^{3/2}$.
\end{proof}

\begin{remark}
(i) The proofs give explicit, though large, constants. The restriction $h\ge h_0$ is used to make $\theta^2\le3/5$, to make the block sizes of the schedules at least a fixed power of $n$, and to absorb polynomial factors in $h$ into powers of $n$.

(ii) In \cref{thm:hidden-upper} the schedule law is explicit (\cref{sec:schedule}) and can be sampled in time polynomial in $n$; the conditional laws inside each round are computed by Gaussian elimination, a cost the round count does not include.
\end{remark}

\section{Gaussian facts on the tree}\label{sec:gauss}

\begin{lemma}[Conditional covariances]\label{lem:cond}
Let $U$ be a set of vertices and $u,w$ vertices not in $U$.
\begin{enumerate}
\item[(a)] $\Cov(X_u,X_w\mid X_U)\ge0$, with equality if the path from $u$ to $w$ contains a vertex of $U$.
\item[(b)] $\Cov(X_u,X_w\mid X_U)\le\theta^{d(u,w)}\Var(X_w\mid X_U)\le\theta^{d(u,w)}$.
\item[(c)] If $U\subseteq U'$ and $u,w\notin U'$, then $\Cov(X_u,X_w\mid X_{U'})\le\Cov(X_u,X_w\mid X_U)$.
\item[(d)] If $B$ is a set of leaves disjoint from $U$, then $\Cov(Y_B\mid X_U)\succeq(1-\theta^2)I$. In particular $\Var(Y_i\mid X_U)\ge1-\theta^2$ for every leaf $i\notin U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The density of $X$ is proportional to $\exp(-\frac12x^\top\mathcal Jx)$, where
\[
x^\top\mathcal Jx=x_o^2+\sum_{v\to u}\frac{(x_u-\theta x_v)^2}{1-\theta^2},
\]
the sum running over edges from a parent $v$ to a child $u$. Thus $\mathcal J$ is positive definite, $\mathcal J_{uv}=-\theta/(1-\theta^2)$ for every edge and $\mathcal J_{uv}=0$ for other pairs $u\ne v$. The conditional law of $X_{U^c}$ given $X_U$ has precision matrix $\mathcal J'=\mathcal J_{U^cU^c}$, which is positive definite with nonpositive off-diagonal entries. Choose $\alpha$ larger than every diagonal entry of $\mathcal J'$ and larger than $\lambda_{\max}(\mathcal J')/2$, and write $\mathcal J'=\alpha(I-N)$. Then $N$ has nonnegative entries and its eigenvalues lie in $(-1,1)$, so $(\mathcal J')^{-1}=\alpha^{-1}\sum_{k\ge0}N^k$ has nonnegative entries. Its $(u,w)$ entry is positive only if $u$ and $w$ are joined by a path of nonzero entries of $N$, that is, by a path of $T$ avoiding $U$. In a tree the path from $u$ to $w$ is unique.

(b) Let $u=v_0,v_1,\dots,v_d=w$ be the path. If it meets $U$ the covariance is $0$ by (a). Otherwise, for $0\le k<d$ let $U_k$ be the set of vertices of $U$ in the component of $v_k$ after removing the edge $\{v_k,v_{k+1}\}$. By the Markov property of the tree, given $X_{v_{k+1}}$ the vector $(X_{v_k},X_{U_k})$ is independent of $(X_{v_{k+2}},\dots,X_{v_d},X_{U\setminus U_k})$, and given $X_{v_k}$ the vector $X_{U_k}$ is independent of $X_{v_{k+1}}$. Write $X_{U_k}=aX_{v_k}+\zeta$ with $\zeta\sim\Nor(0,S)$ independent of $(X_{v_k},X_{v_{k+1}})$; here $S\succ0$ because the law of $X$ given one coordinate is nondegenerate. The pair $(X_{v_{k+1}},X_{v_k})$ has variances $1$ and correlation $\theta$, so given $X_{v_{k+1}}=y$ the variable $X_{v_k}$ has prior $\Nor(\theta y,1-\theta^2)$, and the observation $X_{U_k}$ adds precision $\pi_k=a^\top S^{-1}a\ge0$. Hence
\begin{equation}\label{eq:slope}
\begin{aligned}
\E[X_{v_k}\mid X_{v_{k+1}},\dots,X_{v_d},X_U]&=\E[X_{v_k}\mid X_{v_{k+1}},X_{U_k}]=\beta_kX_{v_{k+1}}+f_k(X_{U_k}),\\
\beta_k&=\frac{\theta}{1+(1-\theta^2)\pi_k}\in(0,\theta].
\end{aligned}
\end{equation}
Iterating with the tower property gives $\E[X_{v_0}\mid X_{v_d},X_U]=(\prod_{k<d}\beta_k)X_{v_d}+f(X_U)$, hence $\Cov(X_{v_0},X_{v_d}\mid X_U)=\prod_{k<d}\beta_k\cdot\Var(X_{v_d}\mid X_U)$. Finally $\Var(X_w\mid X_U)\le\Var(X_w)=1$.

(c) It suffices to add one vertex $a$. Gaussian conditioning gives
\[
\Cov(X_u,X_w\mid X_{U\cup\{a\}})=\Cov(X_u,X_w\mid X_U)-\frac{\Cov(X_u,X_a\mid X_U)\Cov(X_w,X_a\mid X_U)}{\Var(X_a\mid X_U)},
\]
and the subtracted term is nonnegative by (a).

(d) For $i\in B$ write $Y_i=\theta X_{\mathrm{par}(i)}+\sqrt{1-\theta^2}\,\xi_i$. The vector $(\xi_i)_{i\in B}$ is independent of $(X_{\mathrm{par}(i)})_{i\in B}$ and of $X_U$, because a leaf innovation enters no other vertex. Hence $\Cov(Y_B\mid X_U)=\theta^2\Cov((X_{\mathrm{par}(i)})_{i\in B}\mid X_U)+(1-\theta^2)I$.
\end{proof}

For a vertex $v$ and a set $U$ of vertices not containing $v$, write $X_U=aX_v+\zeta$ with $\zeta$ independent of $X_v$, and call $\pi(v;U)=a^\top\Cov(\zeta)^{-1}a$ the \emph{information} of $U$ about $v$ (with $\pi(v;\emptyset)=0$). Since $\Var(X_v)=1$,
\begin{equation}\label{eq:info}
\Var(X_v\mid X_U)=\frac{1}{1+\pi(v;U)},\qquad 1-\Var(X_v\mid X_U)=\frac{\pi(v;U)}{1+\pi(v;U)} .
\end{equation}
We call the last quantity the \emph{reduction} of $v$ by $U$. If $X_{U_1}$ and $X_{U_2}$ are conditionally independent given $X_v$, then $\pi(v;U_1\cup U_2)=\pi(v;U_1)+\pi(v;U_2)$. The reduction is nondecreasing in $U$.

\begin{lemma}[Normalized sums]\label{lem:sums}
Let $v$ be a vertex of height $a\ge1$ and $Z_v=(b\theta)^{-a}\sum_{i\in\Leaves_v}Y_i$. Then $Z_v=X_v+\eta_v$, where $\eta_v\sim\Nor(0,\tau_a)$ is independent of $X_v$ and of all $X_u$ with $u$ not strictly below $v$, and
\[
\tau_a=(1-\theta^2)\sum_{r=1}^a(b\theta^2)^{-r},\qquad \frac{a}{3e^A}\le\tau_a\le e^Aa\quad(h\ge h_0).
\]
For every set $W$ of vertices not strictly below $v$, the conditional law of $X_v$ given $(X_W,Y_{\Leaves_v})$ equals its conditional law given $(X_W,Z_v)$. In particular the reduction of $v$ by $\Leaves_v$ is $1/(1+\tau_a)$.
\end{lemma}

\begin{proof}
For a leaf $i\in\Leaves_v$, unrolling the recursion along the path from $v$ gives $Y_i=\theta^aX_v+\sqrt{1-\theta^2}\sum_u\theta^{\mathrm{ht}(u)}\xi_u$, the sum over the vertices $u$ strictly below $v$ on the path to $i$, including $i$. Summing over $i$, each $u$ at height $a-r$ is counted $b^{a-r}$ times, so
\[
Z_v=X_v+\sqrt{1-\theta^2}\sum_{u}(b\theta)^{\mathrm{ht}(u)-a}\xi_u ,
\]
the sum over all vertices $u$ strictly below $v$. There are $b^r$ such vertices at height $a-r$, which gives the variance $\tau_a$. The noise is a function of innovations strictly below $v$, hence independent of $X_v$ and of every $X_u$ with $u$ not strictly below $v$. The bounds on $\tau_a$ follow from \eqref{eq:theta-small} and $1-\theta^2\ge2/5$.

Given $X_v$, the vector $Y_{\Leaves_v}$ is independent of $X_W$ and has law $\Nor(\theta^aX_v\mathbf 1,\Sigma')$, where $\Sigma'$ is invariant under the automorphisms of the subtree. These act transitively on $\Leaves_v$, so $\mathbf 1$ is an eigenvector of $\Sigma'$, say $\Sigma'\mathbf 1=\lambda\mathbf 1$. The likelihood of $x=X_v$ is proportional to $\exp(\theta^ax\lambda^{-1}\mathbf 1^\top y-\frac12\theta^{2a}x^2\lambda^{-1}n_v)$ with $n_v=|\Leaves_v|$, which depends on $y=Y_{\Leaves_v}$ only through $\mathbf 1^\top y$, that is through $Z_v$. Hence $Z_v$ is sufficient and the conditional laws coincide. Since $\Var(X_v)=1$, $\Var(X_v\mid Z_v)=\tau_a/(1+\tau_a)$.
\end{proof}

The next lemma is the main tool for the upper bounds. Wen, Liang and Lu write the conditional correlation of two leaves of a Gaussian tree as a product of edge factors computed from message precisions \cite[Appendix~C.1, equation~(5)]{WenLiangLu26}. Part~(a) is an equivalent product in terms of the side evidence of the path vertices, in the form used for the binary tree in \cite[Appendix~D.1]{WenLiangLu26}. Part~(b) is the estimate we need: it adds the factor $(1+jb^{-\ell})^{-2}$ when the observed leaves are spread out. At $b\theta^2=1$ and $\ell=1$ it matches, up to a constant factor, the lower bound $b^{-j}/(2j^2)$ on the conditional correlation that holds for every observed set \cite[Lemma~19]{WenLiangLu26}.

\begin{lemma}[Covariance along a partially observed path]\label{lem:path}
Let $R$ be a set of leaves and $i\ne l$ leaves not in $R$, with $j=r(i,l)$. Let $i=v_0,v_1,\dots,v_{2j}=l$ be the path, so $\mathrm{ht}(v_k)=\min\{k,2j-k\}$. For $0<k<2j$ let $\sigma_k$ be the reduction of $v_k$ by the leaves of $R$ that lie in the components of $T\setminus\{v_k\}$ containing neither $v_{k-1}$ nor $v_{k+1}$. Define $t_1=0$ and, for $1\le k<2j$,
\[
x_k=\frac{t_k+\sigma_k-2t_k\sigma_k}{1-t_k\sigma_k},\qquad t_{k+1}=\theta^2x_k .
\]
\begin{enumerate}
\item[(a)] (Product formula.) $\displaystyle\Cov(Y_i,Y_l\mid Y_R)=\theta^{2j}\prod_{k=1}^{2j-1}\frac{1-\sigma_k}{1-t_k\sigma_k}$.
\item[(b)] (Decay.) Let $0\le\ell\le h$ and suppose that $R$ meets every subtree of height $\ell$. Then for $h\ge h_0$,
\[
\Cov(Y_i,Y_l\mid Y_R)\le C_1\,b^{-j}\bigl(1+jb^{-\ell}\bigr)^{-2}.
\]
\end{enumerate}
In all cases $0\le\Cov(Y_i,Y_l\mid Y_R)\le\theta^{2j}\le e^Ab^{-j}$.
\end{lemma}

\begin{proof}
(a) Let $E_k$ be the set of leaves of $R$ in the component of $v_k$ after removing the edge $\{v_k,v_{k+1}\}$, let $\pi_k=\pi(v_k;E_k)$, let $s_k$ be the information of the side leaves defining $\sigma_k$, and let $\iota_k=\pi(v_k;E_{k-1})$ for $k\ge1$. Since $i\notin R$ and $i$ is a leaf, $E_0=\emptyset$ and $\pi_0=0$. For $0<k<2j$, $E_k$ is the disjoint union of $E_{k-1}$ and the side leaves of $v_k$, which are conditionally independent given $X_{v_k}$, so $\pi_k=\iota_k+s_k$. Write $X_{E_k}=aX_{v_k}+\zeta$ as above and $X_{v_k}=\theta X_{v_{k+1}}+\sqrt{1-\theta^2}\,\xi$ with $\xi$ independent of $(X_{v_{k+1}},\zeta)$. This is possible whether $v_{k+1}$ is the parent or a child of $v_k$, because $(X_{v_k},X_{v_{k+1}})$ is a pair of standard normal variables with correlation $\theta$ and $\zeta$ is independent of the pair. Then $X_{E_k}=\theta aX_{v_{k+1}}+\zeta'$ with $\Cov(\zeta')=S+(1-\theta^2)aa^\top$, and the Sherman--Morrison formula gives
\begin{equation}\label{eq:iota}
\iota_{k+1}=\frac{\theta^2\pi_k}{1+(1-\theta^2)\pi_k},\qquad\text{so}\qquad 1+\iota_{k+1}=\frac{1+\pi_k}{1+(1-\theta^2)\pi_k}.
\end{equation}
By \eqref{eq:slope} applied with $U=R$, and since $l$ is a leaf, so that all of $R$ lies in $E_{2j-1}$,
\[
\Cov(Y_i,Y_l\mid Y_R)=\prod_{k=0}^{2j-1}\frac{\theta}{1+(1-\theta^2)\pi_k}\cdot\frac{1}{1+\iota_{2j}}
=\theta^{2j}\prod_{k=0}^{2j-1}\frac{1+\iota_{k+1}}{1+\pi_k}\cdot\frac1{1+\iota_{2j}}
=\theta^{2j}\prod_{k=1}^{2j-1}\frac{1+\iota_k}{1+\iota_k+s_k},
\]
where we used \eqref{eq:iota}, \eqref{eq:info} for $\Var(Y_l\mid Y_R)$, and $\pi_0=0$. Put $t_k=\iota_k/(1+\iota_k)$ and note $\sigma_k=s_k/(1+s_k)$. A direct computation gives $(1+\iota_k)/(1+\iota_k+s_k)=(1-\sigma_k)/(1-t_k\sigma_k)$ and shows that $x_k=\pi_k/(1+\pi_k)$; by \eqref{eq:iota}, $t_{k+1}=\theta^2\pi_k/(1+\pi_k)=\theta^2x_k$. Also $t_1=\iota_1/(1+\iota_1)=0$ because $\pi_0=0$. This proves (a).

The final assertion follows from (a), since every factor lies in $[0,1]$, and from \eqref{eq:theta-small}.

(b) Since $(1-\sigma)/(1-t\sigma)=1-\sigma(1-t)/(1-t\sigma)\le\exp(-\sigma+t\sigma)$ and the factor at $k=j$ is at most $1$,
\begin{equation}\label{eq:path-exp}
\Cov(Y_i,Y_l\mid Y_R)\le\theta^{2j}\exp\Bigl(-\sum_{k\ne j}\sigma_k+\sum_k t_k\sigma_k\Bigr),
\end{equation}
where here and below $k$ ranges over $1\le k\le 2j-1$.

\emph{Upper bound on $\sigma_k$.} For $k\ne j$ the side leaves of $v_k$ lie below $v_k$, so by monotonicity of the reduction and \cref{lem:sums}, $\sigma_k\le1/(1+\tau_{a})\le C/(1+a)$ with $a=\mathrm{ht}(v_k)$. Each height $a\in\{1,\dots,j-1\}$ occurs for two values of $k\ne j$, and $\sigma_j\le1$, so $\sum_k\sigma_k^2\le C$.

\emph{The cross term.} From $x_k(1-t_k\sigma_k)=t_k+\sigma_k-2t_k\sigma_k$ and $t_k+\sigma_k\le2$ we get $x_k\le t_k+\sigma_k$, so $t_{k+1}\le\theta^2(t_k+\sigma_k)$ and, since $t_1=0$, $t_k\le\sum_{q<k}\theta^{2(k-q)}\sigma_q$. Hence
\[
\sum_kt_k\sigma_k\le\sum_{q<k}\theta^{2(k-q)}\frac{\sigma_q^2+\sigma_k^2}{2}\le\frac{\theta^2}{1-\theta^2}\sum_k\sigma_k^2\le C .
\]

\emph{Lower bound on $\sigma_k$.} Let $k\ne j$ with $a=\mathrm{ht}(v_k)>\ell$. The side leaves of $v_k$ fill $b-1$ subtrees of height $a-1\ge\ell$, which together contain $N_a=\alpha b^{a-\ell}$ subtrees of height $\ell$, where $\alpha=(b-1)/b$. Choose one leaf of $R$ in each of them and let $\Theta$ be their average divided by $\theta^a$. As in the proof of \cref{lem:sums}, $\Theta=X_{v_k}+\eta$ with $\eta$ independent of $X_{v_k}$ and
\[
\Var(\eta)=\frac{1-\theta^2}{\alpha}\sum_{r=1}^{a-\ell}(b\theta^2)^{-r}+\frac{1-\theta^{2\ell}}{\alpha b^{a-\ell}\theta^{2a}} .
\]
Indeed, a vertex at depth $r\le a-\ell$ below $v_k$ in the side subtrees lies above $b^{a-\ell-r}$ of the chosen leaves, there are $\alpha b^r$ such vertices, and each chosen leaf carries in addition its own innovations along the last $\ell$ edges, of total variance $1-\theta^{2\ell}$. By \eqref{eq:band}, $\theta^2\ge e^{-A/h}/b$, so $(1-\theta^2)/\alpha\le1+A/h$; also $(b\theta^2)^{-r}\le e^{Ar/h}\le1+Ae^Ar/h$ for $r\le h$, and $b^{\ell}/(b\theta^2)^a\le e^Ab^\ell$. Hence $\Var(\eta)\le a+Ca^2/h+C_2b^{\ell}$, and with $q=b^{-\ell}$ and the reduction by the single statistic $\Theta$,
\[
\sigma_k\ \ge\ \frac{1}{1+\Var(\eta)}\ \ge\ \frac1{a+C_3/q+Ca^2/h}\ \ge\ \frac1{a+C_3/q}-\frac Ch ,
\]
where $C_3=C_2+1$ and we used $1/(x+y)\ge1/x-y/x^2$. On each half of the path the heights $a=\ell+1,\dots,j-1$ occur once, so by comparison with an integral
\[
\sum_{a=\ell+1}^{j-1}\Bigl(\frac{1}{a+C_3/q}-\frac Ch\Bigr)\ge\log\frac{j+C_3/q}{\ell+1+C_3/q}-C\ge\log(1+qj)-C,
\]
because $\ell+1\le1+\log_b(1/q)\le C/q$. If $j-1<\ell+1$ the left side is $0$ and $qj\le C$, so the inequality still holds after enlarging $C$. Therefore $\sum_{k\ne j}\sigma_k\ge2\log(1+qj)-C$. Inserting the three estimates in \eqref{eq:path-exp} and using $\theta^{2j}\le e^Ab^{-j}$ proves (b).
\end{proof}

\begin{lemma}[Ancestors at a fixed height]\label{lem:roots}
Let $1\le j\le h$ and let $g_1,\dots,g_N$ be the $N=b^{h-j}$ vertices of height $j$. Let $V=(X_{g})_g$, $\Gamma=\Cov(V)$ and $K=\Cov(\E[V\mid Y])$. Then
\[
K=\Gamma^2(\Gamma+\tau_jI)^{-1},\qquad K_{gg}\ge\frac{1}{1+\tau_j},\qquad \tr K^2\le C_4\frac{N}{j^2}.
\]
\end{lemma}

\begin{proof}
Given $V$, the leaf sets $\Leaves_g$ are independent, and the law of $Y_{\Leaves_g}$ depends on $V$ only through $X_g$. By \cref{lem:sums} the vector $Z=(Z_g)_g$ is sufficient for $V$, and $Z=V+\eta$ with $\eta\sim\Nor(0,\tau_jI)$ independent of $V$. Hence $\E[V\mid Y]=\E[V\mid Z]=\Gamma(\Gamma+\tau_jI)^{-1}Z$, whose covariance is $\Gamma(\Gamma+\tau_jI)^{-1}\Gamma=\Gamma^2(\Gamma+\tau_jI)^{-1}$. Next, $K_{gg}=1-\Var(X_g\mid Y)\ge1-\Var(X_g\mid Y_{\Leaves_g})=1/(1+\tau_j)$.

For the trace, put $h'=h-j$. For $0\le u\le h'$ let $P_u$ be the orthogonal projection onto vectors that are constant on the blocks of $b^u$ vertices $g$ with a common ancestor at height $j+u$. Two vertices $g,g'$ whose lowest common ancestor has height $j+u_0$ satisfy $\Gamma_{gg'}=\theta^{2u_0}$, and $(P_u)_{gg'}=b^{-u}$ if $u\ge u_0$ and $0$ otherwise. With $c_u=(1-\theta^2)(b\theta^2)^u$ for $u<h'$ and $c_{h'}=(b\theta^2)^{h'}$, a telescoping sum gives
\[
\Gamma=\sum_{u=0}^{h'}c_uP_u .
\]
The projections are nested, $P_uP_{u'}=P_{\max\{u,u'\}}$. On the range of $P_u-P_{u+1}$ (for $u<h'$) and on the range of $P_{h'}$ (for $u=h'$), $\Gamma$ acts as the scalar $\Lambda_u=\sum_{u'\le u}c_{u'}\le e^A(1+u)$, and these ranges have dimension at most $Nb^{-u}$. Since $K\preceq\Gamma^2/\tau_j$ and both are functions of $\Gamma$,
\[
\tr K^2\le\frac{\tr\Gamma^4}{\tau_j^2}\le\frac{9e^{2A}}{j^2}\sum_{u\ge0}Nb^{-u}e^{4A}(1+u)^4\le C_4\frac N{j^2}. \qedhere
\]
\end{proof}

\section{Lower bounds}\label{sec:lower}

\subsection{Visible schedules}

For a set $R$ of leaves and a set $B$ of leaves disjoint from $R$, let $C(B;R)=\Cov(Y_B\mid Y_R)$ and let
\[
\mathcal T(B;R)=\KL\Bigl(P(Y_B\in\cdot\mid Y_R)\,\Big\|\,\bigotimes_{i\in B}P(Y_i\in\cdot\mid Y_R)\Bigr)=-\tfrac12\log\det\Bigl(\diag(C)^{-1/2}\,C\,\diag(C)^{-1/2}\Bigr),
\]
with $C=C(B;R)$, the conditional total correlation of the batch. It does not depend on the values of $Y_R$.

\begin{lemma}[Cost identity]\label{lem:cost}
For a deterministic round sampler with cap $D$ and arbitrary kernels, let $B_1,B_2,\dots$ and $R_0,R_1,\dots$ be the batches and revealed sets obtained by running its batch maps on the coordinates of a target sample $Y\sim P$. Then
\begin{align*}
\KL(P\|Q)&=\E_P\sum_{t=1}^D\Bigl[\mathcal T(B_t;R_{t-1})+\sum_{i\in B_t}\KL\bigl(P(Y_i\in\cdot\mid Y_{R_{t-1}})\,\big\|\,\kappa_{t,i}(\cdot\mid H_{t-1})\bigr)\Bigr]\\
&\ge\E_P\sum_{t=1}^D\mathcal T(B_t;R_{t-1}).
\end{align*}
With exact conditionals the inequality is an equality.
\end{lemma}

This is the cost identity of Ben-Hamu et al.\ \cite{BenHamuGSNK25} in the form of \cite[Propositions~4 and~5]{WenLiangLu26}. We include the short proof.

\begin{proof}
The history after $D$ rounds is a measurable injective function of the output, because each batch is determined by the earlier values, and the output is a function of the history. So $\KL(P\|Q)$ equals the divergence between the laws of the history when the values come from $P$ and when they come from the sampler. The positions $(B_1,\dots,B_{t-1})$ take finitely many values, and on each such event the batch $B_t$ is a function of $Y_{R_{t-1}}$. Hence, when the values come from $P$, the conditional law of $Y_{B_t}$ given $H_{t-1}$ is $P(Y_{B_t}\in\cdot\mid Y_{R_{t-1}})$. The chain rule for relative entropy over the $D$ rounds gives the expected sum of the divergences between $P(Y_{B_t}\in\cdot\mid Y_{R_{t-1}})$ and the product kernel. For a law $\mu$ on $\R^B$ with marginals $\mu_i$ and kernels $\kappa_i$ one has $\KL(\mu\|\otimes_i\kappa_i)=\KL(\mu\|\otimes_i\mu_i)+\sum_i\KL(\mu_i\|\kappa_i)$, with both sides infinite together.
\end{proof}

\begin{lemma}[Many weak signals]\label{lem:tc}
Let $1\le j\le h$, let $g$ be a vertex of height $j$, let $R$ be a set of leaves, and let $S\subseteq\Leaves_g\setminus R$. Put $a_i=\Cov(X_g,Y_i\mid Y_R)$ and $s=\sum_{i\in S}a_i^2$. Then for $h\ge h_0$,
\[
\mathcal T(S;R)\ \ge\ c_1\bigl(s-e^A/b^j\bigr)_+^2 .
\]
\end{lemma}

\begin{proof}
By \cref{lem:cond}(b), $0\le a_i\le\theta^j$, so $a_i^2\le e^A/b^j$ and $s\le e^A$. Let $C=C(S;R)$ and let $\varrho$ be the correlation matrix of $C$. Gaussian conditioning on $X_g$ and \cref{lem:cond}(a) give, for $i\ne l$,
\[
C_{il}=\Cov(Y_i,Y_l\mid Y_R,X_g)+\frac{a_ia_l}{\Var(X_g\mid Y_R)}\ge a_ia_l,
\]
and $\varrho_{il}\ge C_{il}$ because $C_{ii}\le1$. Assume $s>0$ and let $u=a/\sqrt s$. Then
\[
\lambda_{\max}(\varrho)\ge u^\top\varrho u\ge1+\frac1s\sum_{i\ne l}a_i^2a_l^2=1+\frac{s^2-\sum_ia_i^4}{s}\ge1+s-\max_ia_i^2\ge1+\bigl(s-e^A/b^j\bigr).
\]
With $\phi(x)=x-1-\log x\ge0$ and $\sum_k(\lambda_k-1)=\tr(\varrho-I)=0$ we get $\mathcal T(S;R)=\frac12\sum_k\phi(\lambda_k)\ge\frac12\phi(\lambda_{\max})$. Finally $\phi(1+x)\ge x^2/(2(1+x))\ge x^2/(2(1+e^A))$ for $0\le x\le e^A$.
\end{proof}

\begin{lemma}[Information carried by the in-group batches]\label{lem:ingroup}
Let $g$ be a vertex of height $j\ge1$, and let $B_1,\dots,B_D$ be disjoint sets of leaves with union $\Leaves$, with $R_t=B_1\cup\dots\cup B_t$. Put $s_t=\sum_{i\in B_t\cap\Leaves_g}\Cov(X_g,Y_i\mid Y_{R_{t-1}})^2$. Then $\sum_{t=1}^Ds_t\ge c_2/j$.
\end{lemma}

\begin{proof}
Let $\mathcal E=\Leaves\setminus\Leaves_g$ and $F_t=\mathcal E\cup(R_t\cap\Leaves_g)$. The sets $\mathcal E$ and $X_g$ are separated by the parent of $g$ (if $j<h$), so $\Var(X_g\mid Y_{\mathcal E})\ge\Var(X_g\mid X_{\mathrm{par}(g)})=1-\theta^2$. Given $Y_{\mathcal E}$, $X_g$ has a Gaussian law with variance $w\in[1-\theta^2,1]$, and by \cref{lem:sums} the leaves $\Leaves_g$ act on it through $Z_g=X_g+\eta_g$, with $\eta_g\sim\Nor(0,\tau_j)$ independent of $(X_g,Y_{\mathcal E})$. Hence
\[
\Var(X_g\mid Y_{F_0})-\Var(X_g\mid Y_{F_D})=w-\frac{w\tau_j}{w+\tau_j}=\frac{w^2}{w+\tau_j}\ge\frac{(1-\theta^2)^2}{1+e^Aj}\ge\frac{c}{j}.
\]
Reveal the leaves of $B_t\cap\Leaves_g$ one at a time. The decrease of $\Var(X_g\mid\cdot)$ caused by a leaf $i$ is the square of its current covariance with $X_g$ divided by its current variance. The current conditioning set contains $R_{t-1}$, so by \cref{lem:cond}(c),(d) this decrease is at most $\Cov(X_g,Y_i\mid Y_{R_{t-1}})^2/(1-\theta^2)$. Summing over $t$ and $i$ gives $c/j\le\sum_ts_t/(1-\theta^2)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:visible-lower}]
Let $K_0\ge1$ be a constant to be chosen, assume $K_0Dh\le n$, and let $j\le h$ be least with $m=b^j\ge K_0Dh$, so $m<bK_0Dh$. Partition $\Leaves$ into the $N=n/m$ sets $\Leaves_g$ with $\mathrm{ht}(g)=j$. Fix a value of $Y$ and the resulting batches. The total correlation is superadditive over a partition of the batch: by the chain rule,
\[
\mathcal T(B;R)\ge\sum_g\mathcal T(B\cap\Leaves_g;R).
\]
By \cref{lem:tc}, the Cauchy--Schwarz inequality over the at most $D$ nonempty rounds, and \cref{lem:ingroup},
\[
\sum_t\mathcal T(B_t;R_{t-1})\ge c_1\sum_g\sum_t\Bigl(s_{t,g}-\frac{e^A}m\Bigr)_+^2\ge\frac{c_1}D\sum_g\Bigl(\frac{c_2}j-\frac{De^A}m\Bigr)_+^2 .
\]
If $K_0\ge2e^A/c_2$, then $De^A/m\le e^A/(K_0h)\le c_2/(2j)$, and the right side is at least $c_1c_2^2N/(4Dj^2)$. Since $j\le h$ and $N\ge n/(bK_0Dh)$, this is at least $cn/(D^2h^3)$ for every value of $Y$. \Cref{lem:cost} completes the proof. For a randomized sampler, apply this to $Q_s$ for $\pi$-almost every $s$ and integrate.
\end{proof}

\subsection{Hidden schedules}

\begin{proof}[Proof of \cref{thm:hidden-lower}]
Choose $j$, $m=b^j$ and the vertices $g$ of height $j$ as in the previous proof, with $K_0$ to be fixed below, and let $V=(X_g)_g\in\R^N$, $\Gamma$ and $K$ be as in \cref{lem:roots}. Fix a sampler with cap $D$ and exact conditionals. Pad it with empty batches so that it always runs $D$ rounds, and let $\mathcal F_t=\sigma(S,H_t)$.

\emph{The martingale.} For a set $R$ of leaves, $\E_P[V\mid Y_R]$ is a linear function of $Y_R$. Let $X_t$ be this function for $R=R_t$, evaluated at the generated values. Put $C_t=C(B_t;R_{t-1})$, $\mathsf D_t=\diag(C_t)$ and $H_t=\Cov(V,Y_{B_t}\mid Y_{R_{t-1}})C_t^{-1}$; these are $\mathcal F_{t-1}$-measurable and depend only on positions. Gaussian conditioning gives the identity of linear functions
\[
X_t=X_{t-1}+H_t\bigl(Y_{B_t}-\E_P[Y_{B_t}\mid Y_{R_{t-1}}]\bigr),
\]
valid for all values, since two linear functions that agree $P$-almost surely agree everywhere. Under the sampler, given $\mathcal F_{t-1}$, the vector $Y_{B_t}-\E_P[Y_{B_t}\mid Y_{R_{t-1}}]$ is $\Nor(0,\mathsf D_t)$. So $X_0=0$, the increments of $(X_t)$ are conditionally $\Nor(0,H_t\mathsf D_tH_t^\top)$, and $X:=X_D=\E_P[V\mid Y]$ evaluated at the output is a fixed linear function of the output.

\emph{Two pathwise identities.} The decrease $\Cov(V\mid Y_{R_{t-1}})-\Cov(V\mid Y_{R_t})$ equals $H_tC_tH_t^\top$, so telescoping gives, on every path,
\[
\sum_{t=1}^DH_tC_tH_t^\top=\Cov(V)-\Cov(V\mid Y)=K .
\]
Put $W=\sum_tH_t\mathsf D_tH_t^\top$. By \cref{lem:cond}(d), $\mathsf D_t\preceq I\preceq C_t/(1-\theta^2)$, so $W\preceq C_*K$ with $C_*=1/(1-\theta^2)\le5/2$.

\emph{A deficit on every path.} Fix $g$ and a round $t$, let $\mathsf h$ be the row of $H_t$ indexed by $g$ and $a=\mathsf hC_t=\Cov(X_g,Y_{B_t}\mid Y_{R_{t-1}})$. The entry $\mathsf h_i$ is the partial regression coefficient $\Cov(X_g,Y_i\mid Y_{R_{t-1}\cup B_t\setminus\{i\}})/\Var(Y_i\mid Y_{R_{t-1}\cup B_t\setminus\{i\}})$, so by \cref{lem:cond}, $0\le\mathsf h_i\le\theta^j/(1-\theta^2)$, because every leaf is at distance at least $j$ from $g$. Since $\mathsf h\ge0$ and $C_t\ge0$ entrywise, $a_i\ge\mathsf h_i(C_t)_{ii}$, and as in the proof of \cref{lem:tc}, $(C_t)_{il}\ge a_ia_l$ for $i\ne l$. With $q_i=\mathsf h_i^2(C_t)_{ii}\le C_3'/m$, where $C_3'=e^A/(1-\theta^2)^2$, we get
\[
\bigl(H_t(C_t-\mathsf D_t)H_t^\top\bigr)_{gg}=\sum_{i\ne l}\mathsf h_i\mathsf h_l(C_t)_{il}\ge\sum_{i\ne l}q_iq_l\ge\Bigl(\sum_iq_i\Bigr)^2-\frac{C_3'}m\sum_iq_i .
\]
Summing over $t$ and writing $\Delta_g=K_{gg}-W_{gg}$ and $W_{gg}=\sum_t\sum_iq_i$, the Cauchy--Schwarz inequality gives $\Delta_g\ge W_{gg}^2/D-C_3'W_{gg}/m$. By \cref{lem:roots,lem:sums}, $K_{gg}\ge1/(1+\tau_j)\ge c_0/j$. If $W_{gg}\le K_{gg}/2$, then $\Delta_g\ge K_{gg}/2\ge c_0/(2j)$. Otherwise $W_{gg}\ge c_0/(2j)$ and, if $K_0\ge4C_3'/c_0$, then $C_3'/m\le C_3'/(K_0Dh)\le c_0/(4jD)$, so $\Delta_g\ge W_{gg}c_0/(4jD)\ge c_0^2/(8j^2D)$. In both cases $\Delta_g\ge c_0^2/(8j^2D)$, hence on every path
\begin{equation}\label{eq:deficit}
\tr W\le\tr K-L,\qquad L=\frac{c_0^2N}{8Dj^2}.
\end{equation}

\emph{The method of mixtures.} For fixed $z\in\R^N$ the process $\exp(z^\top X_t-\frac12z^\top W_tz)$, with $W_t=\sum_{u\le t}H_u\mathsf D_uH_u^\top$, is an $(\mathcal F_t)$-martingale by the Gaussian moment generating function, so its expectation at time $D$ is $1$; the expectation includes the seed. Let $\lambda>0$ and integrate $z$ against $\Nor(0,\lambda I)$. By Fubini's theorem,
\[
1=\E\Bigl[\det(I+\lambda W)^{-1/2}\exp\Bigl(\frac\lambda2X^\top(I+\lambda W)^{-1}X\Bigr)\Bigr].
\]
Now $\log\det(I+\lambda W)\le\lambda\tr W\le\lambda(\tr K-L)$ by \eqref{eq:deficit}, and $(I+\lambda W)^{-1}\succeq(I+\lambda C_*K)^{-1}$. With $f(y)=\frac\lambda2(\Phi y)^\top(I+\lambda C_*K)^{-1}\Phi y$, where $X=\Phi Y$, this gives $\int e^f\,dQ\le\exp(\frac\lambda2(\tr K-L))$. The function $f$ depends on the output only.

\emph{The Gibbs inequality.} For measurable $f$ with $\int|f|\,dP<\infty$ one has $\KL(P\|Q)\ge\int f\,dP-\log\int e^f\,dQ$; if $P\ll Q$ with density $\rho$ this is Jensen's inequality applied to $\log\int e^f\rho^{-1}\,dP\le\log\int e^f\,dQ$, and otherwise the left side is infinite \cite{DonskerVaradhan75}. Since $\Cov_P(X)=K$,
\[
\KL(P\|Q)\ge\frac\lambda2\tr\bigl(K(I+\lambda C_*K)^{-1}\bigr)-\frac\lambda2(\tr K-L)\ge\frac\lambda2\bigl(L-\lambda C_*\tr K^2\bigr),
\]
because $\tr K-\tr(K(I+\lambda C_*K)^{-1})=\tr(\lambda C_*K^2(I+\lambda C_*K)^{-1})\le\lambda C_*\tr K^2$. Taking $\lambda=L/(2C_*\tr K^2)$ and using \cref{lem:roots},
\[
\KL(P\|Q)\ge\frac{L^2}{8C_*\tr K^2}\ge\frac{c_0^4N^2/(64D^2j^4)}{8C_*C_4N/j^2}=c\,\frac{N}{D^2j^2}\ge c\,\frac{n}{D^3h^3},
\]
since $N\ge n/(bK_0Dh)$ and $j\le h$.
\end{proof}

\begin{remark}
The quadratic variation $W$ depends on the seed and on the path, so the exponential martingale is not a function of the output and cannot serve as a test. Integrating over $z$ replaces $W$ by the bounds $\tr W\le\tr K-L$ and $W\preceq C_*K$, which hold on every path. The resulting test sees the deficit only through $L^2/\tr K^2$, of order $N/(D^2j^2)$, while the visible bound charges every round separately and obtains $N/(Dj^2)$.
\end{remark}

\section{The upper bound for visible schedules}\label{sec:visible-upper}

Number each leaf by its child indices $(x_1,\dots,x_h)\in\{0,\dots,b-1\}^h$ from the root down and give it the \emph{reversed-digit rank} $\sum_{k=1}^hx_kb^{k-1}$.

\begin{lemma}[Runs of ranks]\label{lem:runs}
Let $0\le d\le h$. Two distinct leaves whose ranks differ by less than $b^{h-d}$ satisfy $r(i,l)>d$. In a set of at most $b^{h-d}$ consecutive ranks, a leaf has at most $b^{r-d}$ partners $l$ with $r(i,l)=r$, for each $r>d$. The first $\lceil pn\rceil$ ranks, $0<p\le1$, meet every subtree of height $\lceil\log_b(1/p)\rceil$.
\end{lemma}

\begin{proof}
Ranks $x\ne y$ with $|x-y|<b^{h-d}$ differ modulo $b^{h-d}$, so the leaves differ in one of their first $h-d$ digits and their common ancestor has depth less than $h-d$. Partners at height $r$ have ranks congruent to that of $i$ modulo $b^{h-r}$, and a run of $b^{h-d}$ consecutive integers contains at most $b^{r-d}$ of them. The ranks below $b^{h-\ell}$ are the leaves whose last $\ell$ digits vanish, one in each subtree of height $\ell$, and $b^{h-\ell}\le pn$ when $\ell\ge\log_b(1/p)$.
\end{proof}

\begin{lemma}[Pairwise control of the cost; {\cite[Lemma~18]{WenLiangLu26}}]\label{lem:batchcost}
Let $R$ and $B$ be disjoint sets of leaves. Then
\[
\mathcal T(B;R)\le\frac{1}{2(1-\theta^2)^3}\sum_{i<l\in B}\Cov(Y_i,Y_l\mid Y_R)^2 ,
\]
the sum running over unordered pairs.
\end{lemma}

This is the upper half of \cite[Lemma~18]{WenLiangLu26}; we include the proof.

\begin{proof}
Let $C=C(B;R)$ and let $\varrho$ be its correlation matrix. By \cref{lem:cond}(d), $C\succeq(1-\theta^2)I$, and the diagonal of $C$ is at most $1$, so $\varrho\succeq(1-\theta^2)I$. With $\phi(x)=x-1-\log x$ and the eigenvalues $\lambda_k\ge1-\theta^2$ of $\varrho$, the inequality $\phi(x)\le(x-1)^2/(2\min\{x,1\})$ gives
\[
\mathcal T(B;R)=\frac12\sum_k\phi(\lambda_k)\le\frac{1}{4(1-\theta^2)}\fro{\varrho-I}^2=\frac{1}{2(1-\theta^2)}\sum_{i<l}\varrho_{il}^2 ,
\]
and $\varrho_{il}\le\Cov(Y_i,Y_l\mid Y_R)/(1-\theta^2)$. For $x\ge1$ the inequality for $\phi$ follows from $\phi(1)=\phi'(1)=0$ and $\phi''\le1$ on $[1,\infty)$; for $0<x<1$ the difference $(1-x)^2/(2x)-\phi(x)$ vanishes at $x=1$ and has derivative $-(1-x)^2/(2x^2)\le0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:visible-upper}]
Let $q_0=0$ and $q_k=2^{k-1}/h$ for $k\ge1$, stopping at the first $k$ with $q_k\ge1$, which is replaced by $1$. Stage $k$ consists of the ranks in $[\lceil q_kn\rceil,\lceil q_{k+1}n\rceil)$. In stage $k$ let $m_k=b^{d_k}$ be the least power of $b$ with $m_k\ge M(1+q_kh)^{-5/4}$, capped at $n$, and cut the stage into consecutive runs of $n/m_k$ ranks (the last one possibly shorter); each run is one round. Since $M\ge\sqrt{n/h}$, we have $m_k\ge b^{h/3}$ for $h\ge h_0$, so $d_k\ge h/3$.

\emph{Rounds.} Stage $k$ has at most $n\max\{q_k,1/h\}+1\le n(1+q_kh)/h+1$ ranks, so it has at most $2+(1+q_kh)m_k/h\le2+bM(1+q_kh)^{-1/4}/h$ rounds. There are at most $\log_2h+3$ stages and $q_kh=2^{k-1}$ for $k\ge1$, so the total is at most $CM/h+C\log h$.

\emph{Cost.} By \cref{lem:cost} the divergence is $\sum_t\mathcal T(B_t;R_{t-1})$, the sum over rounds. Consider a round of stage $k\ge1$ and put $p=q_k$. The revealed set contains the first $\lceil pn\rceil$ ranks, so by \cref{lem:runs} it meets every subtree of height $\ell=\lceil\log_b(1/p)\rceil$, and $b^{-\ell}\ge p/b$. By \cref{lem:path}(b), $\Cov(Y_i,Y_l\mid Y_{R_{t-1}})\le C_1b^2b^{-r}(1+pr)^{-2}$ with $r=r(i,l)$; for $k=0$ the same bound holds with $p=0$ by \cref{lem:path}. By \cref{lem:runs,lem:batchcost}, each leaf $i$ of the round contributes at most
\[
C\sum_{r>d_k}b^{r-d_k}b^{-2r}(1+pr)^{-4}\le C\,m_k^{-2}(1+pd_k)^{-4}\le C\,m_k^{-2}(1+ph)^{-4}\le C\,M^{-2}(1+ph)^{-3/2},
\]
using $d_k\ge h/3$ and $m_k\ge M(1+ph)^{-5/4}$; if $m_k=n$ the rounds are single leaves and cost nothing. Summing over the at most $n(1+q_kh)/h+1$ leaves of the stage and then over stages,
\[
\KL(P\|Q)\le C\sum_k\Bigl(\frac{n}{hM^2}(1+q_kh)^{-1/2}+\frac1{M^2}\Bigr)\le C\frac{n}{hM^2},
\]
because $(1+q_kh)^{-1/2}$ decays geometrically in $k$ and the number of stages is $O(\log h)$.
\end{proof}

\section{The upper bound for hidden schedules}\label{sec:hidden-upper}

\subsection{The random schedule}\label{sec:schedule}
Let $\beta=\lceil\log_bh\rceil$ and $B=b^\beta$, so $h\le B<bh$. Call the $n/B$ subtrees of height $\beta$ the \emph{$B$-blocks}. Fix $M\ge K_1n^{1/3}$.

\emph{Labels and local ranks.} At every internal vertex $v$ of every $B$-block choose a uniformly random bijection from the children of $v$ to $\{0,\dots,b-1\}$, independently over vertices. For a leaf $x$ of a $B$-block with path $u_0,u_1,\dots,u_\beta=x$ from the root $u_0$ of the block, let its \emph{local rank} be $\mathrm{rk}(x)=\sum_{k=1}^\beta\lambda_{u_{k-1}}(u_k)b^{k-1}$, where $\lambda_v$ is the bijection at $v$. This is the reversed-digit rank after a uniformly random automorphism of the block.

\emph{Stages.} Stage $0$ consists of the leaves of local rank $0$ and, for $1\le s\le\beta$, stage $s$ of the leaves with $b^{s-1}\le\mathrm{rk}(x)<b^s$. Put $p_0=1/B$ and $p_s=b^{s-1}/B$ for $s\ge1$. Each $B$-block has $\nu_0=1$ leaf in stage $0$ and $\nu_s=(b-1)b^{s-1}$ leaves in stage $s\ge1$. Let $\mathcal R^{(s)}$ be the set of leaves of stages $0,\dots,s$, that is, of local rank less than $b^s$.

\begin{lemma}[Representatives]\label{lem:reps}
For $0\le s\le\beta$, $\mathcal R^{(s)}$ contains exactly one leaf in each subtree of height $\beta-s$, these leaves are independent, and each is uniform on the leaves of its subtree. In particular, for $s\ge1$ the set $\mathcal R^{(s-1)}$ meets every subtree of size $1/p_s$, and every leaf belongs to $\mathcal R^{(s)}$ with probability at most $bp_s$.
\end{lemma}

\begin{proof}
A leaf has local rank less than $b^s$ if and only if, below depth $s$ in its block, its path always moves to the child labelled $0$. For a vertex $w$ at depth $s$ of a block there is exactly one such leaf below $w$, obtained by following the children labelled $0$. Each such child is uniform and the choices at different vertices are independent, so the leaf is uniform below $w$, and different $w$ use disjoint sets of labels. Subtrees at depth $s$ of a block have height $\beta-s$ and size $B/b^s$, which equals $1/(bp_s)$ for $s\ge1$ and $1/p_0$ for $s=0$.
\end{proof}

\emph{Rounds.} For each stage $s$ let $m_s=b^{d_s}$ be the least power of $b$ with $m_s\ge M(1+p_sh)^{-7/6}$, capped at $n$. For $h\ge h_0$ we have $m_s\ge M(1+h)^{-7/6}\ge b^{h/4}\ge B$, so every subtree of height $d_s$ (an \emph{$m_s$-block}) is a union of $B$-blocks and contains $N_s=(m_s/B)\nu_s$ leaves of stage $s$. A \emph{slot} of stage $s$ is a pair formed by a $B$-block and a local rank in $[b^{s-1},b^s)$ (or $0$ for $s=0$); it is occupied by one leaf. For every stage $s$ and every $m_s$-block choose a uniformly random bijection from the slots of stage $s$ in that block to $\{1,\dots,N_s\}$, independently over stages and blocks and independently of the labels. Round $k$ of stage $s$ consists of the leaves whose slots are mapped to $k$, one in each $m_s$-block. The stages are run in the order $0,1,\dots,\beta$. The resulting schedule $\omega$ is non-adaptive, and we use exact conditionals.

Each round of stage $s$ has one leaf in each $m_s$-block. Hence two leaves of a round satisfy $r(i,l)>d_s$, and a leaf has at most $b^{r-d_s}$ partners at height $r$ in its round. The number of rounds is
\[
\sum_sN_s\le\sum_s b\,p_s\,m_s\le b^2M\sum_sp_s(1+p_sh)^{-7/6}\le C\frac Mh,
\]
because $p_sh=b^{s-1}h/B\ge b^{s-2}$ for $s\ge1$, so $p_s(1+p_sh)^{-7/6}\le h^{-1}(p_sh)^{-1/6}$ decays geometrically, and $p_0\le1/h$. (If $m_s$ is capped, then $n<M(1+p_sh)^{-7/6}$ and the bound $m_s\le bM(1+p_sh)^{-7/6}$ still holds.) A stage with $m_s=n$ consists of rounds with one leaf. Let $m_*$ be the least $m_s$ over the stages with $m_s<n$; then
\begin{equation}\label{eq:mstar}
m_*\ge M(1+h)^{-7/6}\ge b^{h/4}.
\end{equation}

\subsection{Whitening and the covariance defect}
Fix a schedule $\omega=(B_1,\dots,B_D)$ and let $C_t=C(B_t;R_{t-1})$ and $\mathsf D_t=\diag(C_t)$. For a leaf $i\in B_t$ let $\check R_i=R_{t-1}\cup(B_t\setminus\{i\})$ and define $w_i\in\R^{\Leaves}$ by
\begin{equation}\label{eq:wi}
w_i^\top\Sigma^{-1/2}Y=\frac{Y_i-\E[Y_i\mid Y_{\check R_i}]}{\Var(Y_i\mid Y_{\check R_i})} .
\end{equation}
Under $P$ the vector $z=\Sigma^{-1/2}Y$ has law $\gamma$, so $\langle w_i,w_k\rangle$ is the covariance under $P$ of the two right sides of \eqref{eq:wi}, and $\opn{w_i}^2=1/\Var(Y_i\mid Y_{\check R_i})\le1/(1-\theta^2)$.

\begin{lemma}[Defect formula]\label{lem:defect}
Under the sampler with schedule $\omega$, the law of $z=\Sigma^{-1/2}Y$ is $\Nor(0,I+A_\omega)$ with
\[
A_\omega=-\sum_t\sum_{i\ne l\in B_t}(C_t)_{il}\,w_iw_l^\top ,\qquad \opn{A_\omega}\le\frac{1}{1-\theta^2}\max_t\max_{i\in B_t}\sum_{l\in B_t\setminus\{i\}}(C_t)_{il}.
\]
\end{lemma}

\begin{proof}
Order the leaves by rounds and let $e_t=Y_{B_t}-\E_P[Y_{B_t}\mid Y_{R_{t-1}}]$. Then $Y=\mathsf Le$ for a fixed block lower triangular matrix $\mathsf L$ whose diagonal blocks are identity matrices. Under $P$ the blocks $e_t$ are independent $\Nor(0,C_t)$; under the sampler they are independent $\Nor(0,\mathsf D_t)$, since each coordinate of the batch is drawn from its exact conditional law given the earlier rounds. With $\mathsf C=\diag(C_t)_t$ and $\mathsf D=\diag(\mathsf D_t)_t$ we get $\Sigma=\mathsf L\mathsf C\mathsf L^\top$ and the sampler covariance $\mathsf L\mathsf D\mathsf L^\top$, so $z$ has covariance $I+\Sigma^{-1/2}\mathsf L(\mathsf D-\mathsf C)\mathsf L^\top\Sigma^{-1/2}$. Let $\hat w_i$ be the $i$-th column of $\Sigma^{-1/2}\mathsf L$. Then $\hat w_i^\top z=(\mathsf L^\top\Sigma^{-1}Y)_i=(\mathsf C^{-1}e)_i=(C_t^{-1}e_t)_i$, which is the right side of \eqref{eq:wi} by the partial regression formula. So $\hat w_i=w_i$, and the formula for $A_\omega$ follows because $\mathsf D-\mathsf C$ is minus the off-diagonal part of $\mathsf C$. Finally $U=\Sigma^{-1/2}\mathsf L\mathsf C^{1/2}$ is orthogonal, since $UU^\top=\Sigma^{-1/2}\Sigma\Sigma^{-1/2}=I$, and $A_\omega=U\mathsf C^{-1/2}(\mathsf D-\mathsf C)\mathsf C^{-1/2}U^\top$. The norm bound follows from $C_t\succeq(1-\theta^2)I$ and the row sum bound for $\opn{C_t-\mathsf D_t}$.
\end{proof}

By \cref{lem:path} and the batch structure, for the schedules of \cref{sec:schedule} and $h\ge h_0$,
\begin{equation}\label{eq:opnorm}
\opn{A_\omega}\le\eta:=\frac{e^A}{1-\theta^2}\max_s\sum_{r>d_s}b^{r-d_s}b^{-r}\le\frac{C_5h}{m_*}\le\frac18 ,
\end{equation}
where the maximum is over stages with $m_s<n$.

\subsection{The average defect}
For a stage $s$ write $F^{(s)}_{xy}=b^{-r(x,y)}(1+p_sr(x,y))^{-2}$ for $x\ne y$ and $F^{(s)}_{xx}=1$. The function $r\mapsto b^{-r}(1+p_sr)^{-2}$ is decreasing, so by the ultrametric inequality
\begin{equation}\label{eq:ultra}
F^{(s)}_{ik}\ge\min\{F^{(s)}_{iu},F^{(s)}_{uk}\}\ge F^{(s)}_{iu}F^{(s)}_{uk}.
\end{equation}

\begin{lemma}[Covariances inside stage $s$]\label{lem:stagecov}
Let $i$ be a leaf of stage $s$ in a schedule of \cref{sec:schedule}, let $\check R$ be a set of leaves containing $\mathcal R^{(s-1)}$ (no condition if $s=0$), and let $\check R'$ be $\check R$ with at most one leaf removed. For leaves $x\ne y$ outside $\check R'$, $\Cov(Y_x,Y_y\mid Y_{\check R'})\le C_6F^{(s)}_{xy}$.
\end{lemma}

\begin{proof}
For $s=0$, $p_0h\le1$, so $F^{(0)}_{xy}\ge b^{-r}/4$ and \cref{lem:path} gives the bound $e^Ab^{-r}$. For $s\ge1$, by \cref{lem:reps} the set $\mathcal R^{(s-1)}$ meets every subtree of height $\ell$ with $b^\ell=1/p_s$; after removing one leaf it meets every subtree of height $\ell+1$, because each such subtree contains $b\ge2$ subtrees of height $\ell$. \Cref{lem:path}(b) with $b^{-(\ell+1)}=p_s/b$ gives $C_1b^{-r}(1+p_sr/b)^{-2}\le C_1b^2F^{(s)}_{xy}$.
\end{proof}

For a schedule $\omega$, a stage $s$ and distinct leaves $i,l$, let $E^\omega_{il}$ be the event that $i$ and $l$ lie in a common round of stage $s$, and let $A_{\omega,s}$ be the part of the sum in \cref{lem:defect} over the rounds of stage $s$.

\begin{lemma}[Coincidences]\label{lem:coincide}
Let $s$ be a stage with $m_s<n$, let $i\ne l$ be leaves and let $\mathcal S$ be a set of at most two leaves disjoint from $\{i,l\}$. Then
\[
\Pr\bigl(E^\omega_{il},\ \mathcal S\subseteq\mathcal R^{(s)}\bigr)\le\frac{b^4p_s^{1+|\mathcal S|}}{m_s}.
\]
\end{lemma}

\begin{proof}
On $E^\omega_{il}$ both leaves lie in $\mathcal R^{(s)}$. By \cref{lem:reps}, $\mathcal R^{(s)}$ consists of independent uniform representatives of disjoint subtrees of size $1/(bp_s)$ for $s\ge1$, or $1/p_0$ for $s=0$. So a given set of $k$ distinct leaves lies in $\mathcal R^{(s)}$ with probability at most $(bp_s)^k$. Given the labels, $i$ and $l$ share a round only if they are leaves of stage $s$ in different $m_s$-blocks, and then the two independent uniform bijections send their slots to the same round with probability $1/N_s\le1/(p_sm_s)$.
\end{proof}

\begin{lemma}[Cross terms]\label{lem:cross}
Let $\omega,\nu$ be two schedules, $s$ a stage, and let $E^\omega_{il}$ and $E^\nu_{ku}$ hold. Write $w^\omega_i$ and $w^\nu_k$ for the vectors \eqref{eq:wi} computed in $\omega$ and $\nu$, $F=F^{(s)}$, and $\mathcal R_\nu=\mathcal R^{(s)}$ for $\nu$. Then
\[
|\langle w^\omega_i,w^\nu_k\rangle|\le C_7\Bigl[F_{ik}+\sum_{a\in\mathcal R_\nu\setminus\{k,u\}}F_{ia}F_{ka}\Bigr].
\]
\end{lemma}

\begin{proof}
Let $\check R=\check R^\nu_k$ and $v_k=\Var(Y_k\mid Y_{\check R})\ge1-\theta^2$. Write $\E[Y_k\mid Y_{\check R}]=\sum_{a\in\check R}\gamma_aY_a$, with partial regression coefficients $\gamma_a=\Cov(Y_k,Y_a\mid Y_{\check R\setminus\{a\}})/\Var(Y_a\mid Y_{\check R\setminus\{a\}})$. By \cref{lem:stagecov,lem:cond}, $0\le\gamma_a\le C_6F_{ka}/(1-\theta^2)$. Let $\psi=(w^\omega_i)^\top z$. For a leaf $x$, $\Cov_P(\psi,Y_x)$ is $1$ if $x=i$, $0$ if $x\in\check R^\omega_i$, and $\Cov(Y_i,Y_x\mid Y_{\check R^\omega_i})/\Var(Y_i\mid Y_{\check R^\omega_i})$ otherwise; in all cases $|\Cov_P(\psi,Y_x)|\le CF_{ix}$ by \cref{lem:stagecov}. Hence
\[
|\langle w^\omega_i,w^\nu_k\rangle|=\frac1{v_k}\Bigl|\Cov_P(\psi,Y_k)-\sum_{a\in\check R}\gamma_a\Cov_P(\psi,Y_a)\Bigr|\le C\Bigl[F_{ik}+\sum_{a\in\check R}F_{ka}F_{ia}\Bigr].
\]
Finally $\check R\subseteq\mathcal R_\nu\setminus\{k\}$ contains $u$, and the term $a=u$ is at most $F_{ik}$ by \eqref{eq:ultra}.
\end{proof}

\begin{lemma}[Average defect]\label{lem:average}
For $h\ge h_0$, with $\omega$ drawn as in \cref{sec:schedule}, $\fro{\E A_\omega}^2\le C_8n/M^3$.
\end{lemma}

\begin{proof}
Fix a stage $s$ with $m=m_s<n$ (other stages contribute $0$), put $p=p_s$, $d=d_s$, $F=F^{(s)}$, and let $\mathsf S_{il}=b^{-r(i,l)}\mathbf 1\{r(i,l)>d\}$. Counting leaves at each height as in \eqref{eq:rowsumJ},
\[
\max_i\sum_lF_{il}\le1+\sum_{r\ge1}(1+pr)^{-2}\le\frac2p,\qquad\opn F\le\frac2p,\qquad\max_{il}\mathsf S_{il}\le\frac1m,\qquad\fro{\mathsf S}^2\le\frac{n}{m}.
\]
On $E^\omega_{il}$ we have $r(i,l)>d\ge h/4$, so by \cref{lem:stagecov}, $(C_t)_{il}\le C\mathsf S_{il}(1+ph)^{-2}$. Let $\nu$ be an independent copy of $\omega$. Since $\langle w_iw_l^\top,w_kw_u^\top\rangle=\langle w_i,w_k\rangle\langle w_l,w_u\rangle$,
\[
\fro{\E A_{\omega,s}}^2=\E\langle A_{\omega,s},A_{\nu,s}\rangle\le\frac{C}{(1+ph)^4}\sum_{i\ne l}\sum_{k\ne u}\mathsf S_{il}\mathsf S_{ku}\,\E\bigl[\mathbf 1_{E^\omega_{il}}\mathbf 1_{E^\nu_{ku}}|\langle w^\omega_i,w^\nu_k\rangle||\langle w^\omega_l,w^\nu_u\rangle|\bigr].
\]
Insert \cref{lem:cross} for both factors and expand. Use \cref{lem:coincide} for $\omega$ with $\mathcal S=\emptyset$, and for $\nu$ with $\mathcal S$ the set of summation indices $a,a'$ of the two factors, which are distinct from $k,u$. If $a\ne a'$, or if only one factor has a summation index, the probability is at most $Cp^{1+|\mathcal S|}/m$, and these terms are bounded by the expansion of $G_{ik}G_{lu}$ with $G=F+pF^2$. If $a=a'$ we pay $p$ instead of $p^2$. With $\E\mathbf 1_{E^\omega_{il}}\le Cp/m$ this gives
\[
\fro{\E A_{\omega,s}}^2\le\frac{Cp^2}{m^2(1+ph)^4}\Bigl[\sum_{i,l,k,u}\mathsf S_{il}\mathsf S_{ku}G_{ik}G_{lu}+p\sum_a\Bigl(\sum_{i,l}\mathsf S_{il}F_{ia}F_{la}\Bigr)^2\Bigr].
\]
The first sum is $\tr(G\mathsf SG\mathsf S)\le\opn G^2\fro{\mathsf S}^2\le Cn/(mp^2)$, since $\opn G\le\opn F+p\opn F^2\le6/p$. In the second, $\mathsf S_{il}\le1/m$ and the column sums of $F$ are at most $2/p$, so it is at most $pn(4/(mp^2))^2=Cn/(m^2p^3)$. Since $mp\ge m/B\ge1$,
\[
\fro{\E A_{\omega,s}}^2\le\frac{Cn}{m^3(1+ph)^4}\Bigl(1+\frac1{mp}\Bigr)\le\frac{Cn}{M^3}(1+p_sh)^{-1/2},
\]
by $m_s\ge M(1+p_sh)^{-7/6}$. The square roots $(1+p_sh)^{-1/4}$ are summable over $s$ with a bound depending only on $b$, since $p_sh\ge b^{s-2}$. The triangle inequality over stages proves the lemma.
\end{proof}

\subsection{Concentration of the overlap}

\begin{lemma}[Sensitivity]\label{lem:sensitivity}
Let $\omega,\omega'$ be schedules of the form of \cref{sec:schedule} with the same round sizes, such that all leaves outside a set $\mathcal M$ of $\mu$ leaves are in the same round in $\omega$ and $\omega'$. Then $\nuc{A_\omega-A_{\omega'}}\le C_9\mu h^2/m_*$.
\end{lemma}

\begin{proof}
By \cref{lem:cond}, $(C_t)_{il}\le e^AJ_{il}$, and by the batch structure, for every leaf $i$ of a round of stage $s$,
\begin{equation}\label{eq:rowsum}
\sum_{l\in B_t\setminus\{i\}}J_{il}\le\sum_{r>d_s}b^{r-d_s}b^{-r}\le\frac h{m_*}.
\end{equation}
\emph{Terms with a moved index.} Each term with $i\in\mathcal M$ or $l\in\mathcal M$ is a rank-one matrix of nuclear norm at most $(C_t)_{il}/(1-\theta^2)$. By \eqref{eq:rowsum} these terms, in $\omega$ and in $\omega'$, have total nuclear norm at most $4\mu e^Ah/((1-\theta^2)m_*)$.

\emph{Other terms.} If $i,l\notin\mathcal M$ then they share a round in $\omega$ if and only if they do in $\omega'$. Their conditioning sets $R_{t-1}$ and $R'_{t-1}$ (and $\check R_i$, $\check R'_i$) differ only inside $\mathcal M$. Adding one leaf $a$ to a conditioning set changes $\Cov(Y_i,Y_l\mid\cdot)$ by at most $e^{2A}J_{ia}J_{la}/(1-\theta^2)$, by Gaussian conditioning and \cref{lem:cond}. It changes the vector $w_i$ by at most $CJ_{ia}$ in norm: if $e$ and $e^+$ are the residuals of $Y_i$ before and after adding $a$, then $e^+=e-\kappa(Y_a-\E[Y_a\mid\cdot])$ with $0\le\kappa\le e^AJ_{ia}/(1-\theta^2)$, the residual variances $v,v^+$ lie in $[1-\theta^2,1]$ and differ by at most $\kappa^2$, and $\|e/v-e^+/v^+\|_{L^2(P)}\le\|e-e^+\|/v+\|e^+\|\,|v-v^+|/(vv^+)\le(\kappa+\kappa^2)/(1-\theta^2)^{3/2}\le CJ_{ia}$, where $\|\cdot\|$ is the norm of $L^2(P)$. Passing from one conditioning set to the other one leaf at a time,
\[
|(C_t)_{il}-(C'_t)_{il}|\le C\sum_{a\in\mathcal M}J_{ia}J_{la},\qquad\opn{w_i-w'_i}\le C\sum_{a\in\mathcal M}J_{ia}.
\]
By \eqref{eq:rowsumJ}, $\sum_i\opn{w_i-w'_i}\le C\mu h$, and by \eqref{eq:rowsum} the changes of the vectors cost at most $C\mu h^2/m_*$ in nuclear norm. For the changes of the covariances fix $a\in\mathcal M$ and a round $B_t$ of stage $s$. At most one leaf $i_0$ of $B_t$ lies in the $m_s$-block of $a$, and the other leaves satisfy $\sum_{i\in B_t\setminus\{i_0\}}J_{ia}\le h/m_*$ as in \eqref{eq:rowsum}. Every ordered pair $i\ne l$ has a member different from $i_0$, so
\[
\sum_{i\ne l\in B_t}J_{ia}J_{la}\le\frac{2h}{m_*}\sum_{l\in B_t}J_{la},\qquad\sum_t\sum_{i\ne l\in B_t}J_{ia}J_{la}\le\frac{2h(1+h)}{m_*}
\]
by \eqref{eq:rowsumJ}. Since $\opn{w_i}\opn{w_l}\le1/(1-\theta^2)$, the covariance changes cost at most $C\mu h^2/m_*$.
\end{proof}

\begin{lemma}[Concentration]\label{lem:concentration}
Let $\omega,\nu$ be independent schedules drawn as in \cref{sec:schedule} and $Z=\tr(A_\omega A_\nu)$. Then $\E Z=\fro{\E A_\omega}^2$ and $\log\E e^{2(Z-\E Z)}\le C_{10}nh^7/m_*^4$.
\end{lemma}

\begin{proof}
The first claim follows from independence. The schedules are deterministic functions of independent random elements: for each $B$-block, the family of its labels; and for each stage and $m_s$-block, a uniform bijection of its slots. A change of the labels of one $B$-block, with the bijections fixed, moves at most $B\le bh$ leaves to other rounds and keeps the round sizes. Exchanging the images of two slots in one bijection moves at most two leaves. By \cref{lem:sensitivity} and \eqref{eq:opnorm}, a change that moves $\mu$ leaves of $\omega$ changes $Z$ by at most $\nuc{A_\omega-A_{\omega'}}\opn{A_\nu}\le C\mu h^3/m_*^2$, and similarly for $\nu$.

Expose first the labels of the $B$-blocks one block at a time, then each bijection one value at a time (which slot goes to round $1$, then to round $2$, and so on), first for $\omega$ and then for $\nu$. Let $(Z_k)$ be the Doob martingale of $Z$ along this exposure. For a block of labels, the conditional expectations given two different values differ by at most $CBh^3/m_*^2$. For the next value of a bijection, the conditional law of the bijection given one candidate value is the image of the conditional law given another candidate under the transposition of the two candidates, so the conditional expectations differ by at most $Ch^3/m_*^2$. Hence each increment $Z_k-Z_{k-1}$ lies, given the past, in an interval of length $c_k$, with $c_k\le CBh^3/m_*^2$ for the $2n/B$ label steps and $c_k\le Ch^3/m_*^2$ for the at most $2n$ bijection steps. Hoeffding's lemma \cite{Hoeffding63} applied conditionally to each increment, as in the proof of the Azuma--Hoeffding inequality \cite{Azuma67,McDiarmid89}, gives
\[
\log\E e^{2(Z-\E Z)}\le\frac{4}{8}\sum_kc_k^2\le C\Bigl(\frac nB\frac{B^2h^6}{m_*^4}+n\frac{h^6}{m_*^4}\Bigr)\le C\frac{nh^7}{m_*^4}. \qedhere
\]
\end{proof}

\subsection{From a second moment to forward divergence}

\begin{lemma}[Second moment of a Gaussian scale mixture; Cai, Ma and Wu]\label{lem:secondmoment}
Let $A,A'$ be symmetric $n\times n$ matrices with $\opn A,\opn{A'}\le1/2$, and let $L_A$ be the density of $\Nor(0,I+A)$ with respect to $\gamma$. Then $\int L_AL_{A'}\,d\gamma=\det(I-AA')^{-1/2}$. Consequently, if $\nu_0$ is a law on such matrices and $\bar Q=\int\Nor(0,I+A)\,\nu_0(dA)$, then $1+\chi^2(\bar Q\|\gamma)=\E\det(I-A_1A_2)^{-1/2}$ for independent $A_1,A_2\sim\nu_0$.
\end{lemma}

This is the case of one sample in \cite[Lemma~7]{CaiMaWu15}; we include the computation.

\begin{proof}
We have $L_A(x)=\det(I+A)^{-1/2}\exp(-\frac12x^\top((I+A)^{-1}-I)x)$. The matrix $\mathsf P=(I+A)^{-1}+(I+A')^{-1}-I$ satisfies $\mathsf P\succeq(\frac23+\frac23-1)I\succ0$, so
\[
\int L_AL_{A'}\,d\gamma=\det(I+A)^{-1/2}\det(I+A')^{-1/2}\det\mathsf P^{-1/2},
\]
and $(I+A)\mathsf P(I+A')=(I+A')+(I+A)-(I+A)(I+A')=I-AA'$. The second statement follows by Fubini's theorem.
\end{proof}

\begin{lemma}[Reversing the comparison]\label{lem:reverse}
Let $\{A_\omega\}$ be a finite family of symmetric matrices with $\opn{A_\omega}\le1/4$, let $\omega$ be random, and let $Q_a=\E_\omega\Nor(0,I+aA_\omega)$ for $a\in\{1,2\}$. If $\delta=\chi^2(Q_2\|\gamma)\le1/10$, then $\KL(\gamma\|Q_1)\le C_{11}\delta$ with an absolute constant $C_{11}$.
\end{lemma}

\begin{proof}
Let $L_a=dQ_a/d\gamma$. If $Y\sim Q_2$ and $Z'\sim\gamma$ are independent, then $(Y+Z')/\sqrt2\sim Q_1$, componentwise in $\omega$. Let $Y_0,Z'\sim\gamma$ be independent and $X_0=(Y_0+Z')/\sqrt2$; reweighting by $L_2(Y_0)$ gives $X_0\sim Q_1$, so $L_1(x)=\E[L_2(Y_0)\mid X_0=x]$. Given $X_0=x$, $Y_0\sim\Nor(x/\sqrt2,I/2)$, hence
\[
L_1(x)=\E_ZL_2\bigl((x+Z)/\sqrt2\bigr),\qquad Z\sim\gamma .
\]
By Jensen's inequality, $\int(L_1-1)^2\,d\gamma\le\E_{X,Z}(L_2((X+Z)/\sqrt2)-1)^2=\int(L_2-1)^2\,d\gamma=\delta$, where $X\sim\gamma$ is independent of $Z$ and $(X+Z)/\sqrt2\sim\gamma$. Since $L_2(y)\le C\exp(|y|^2/6)$ (because $(I+2A_\omega)^{-1}\succeq\frac23I$), we may differentiate under the integral in $L_1(x)=\int L_2(y)\,2^{n/2}\varphi(\sqrt2y-x)\,dy$, $\varphi$ the standard Gaussian density, and obtain $\nabla L_1(x)=\E_Z[Z(L_2((x+Z)/\sqrt2)-1)]$. The coordinates of $Z$ are orthonormal in $L^2(\gamma)$, so Bessel's inequality gives $|\nabla L_1(x)|^2\le\E_Z(L_2((x+Z)/\sqrt2)-1)^2$, and integrating in $x$, $\int|\nabla L_1|^2\,d\gamma\le\delta$.

Let $\mathcal G=\{L_1\ge1/2,\ |\nabla L_1|\le1\}$, a closed set. By Chebyshev's inequality, $\gamma(\mathcal G^c)\le4\delta+\delta=5\delta$, and on $\mathcal G$ we have $|\nabla\log L_1|\le2$. Each component density ratio $x\mapsto\det(I+A_\omega)^{-1/2}\exp(-\frac12x^\top((I+A_\omega)^{-1}-I)x)$ has log-Hessian $I-(I+A_\omega)^{-1}\succeq-\frac13I$. For a mixture $L_1=\E_\omega e^{\psi_\omega}$ one has $\nabla^2\log L_1=\E_\mu\nabla^2\psi_\omega+\Cov_\mu(\nabla\psi_\omega)$, where $\mu$ is the law of $\omega$ reweighted by $e^{\psi_\omega(x)}$. Hence $\nabla^2\log L_1\succeq-\frac13I$ everywhere. For $x\in\R^n$ let $y\in\mathcal G$ be a nearest point and $\mathsf d(x)=|x-y|$ the distance to $\mathcal G$. Taylor's formula along the segment gives
\[
-\log L_1(x)\le-\log L_1(y)+2\mathsf d(x)+\tfrac16\mathsf d(x)^2\le\log2+2\mathsf d(x)+\tfrac16\mathsf d(x)^2 .
\]
The function $\mathsf d$ is $1$-Lipschitz and its gradient vanishes almost everywhere on $\mathcal G$, so the Gaussian Poincar\'e inequality \cite{Chernoff81} gives $\Var_\gamma(\mathsf d)\le\gamma(\mathcal G^c)\le5\delta$. Also $(\E_\gamma\mathsf d)^2=(\E_\gamma\mathsf d\mathbf 1_{\mathcal G^c})^2\le5\delta\,\E_\gamma\mathsf d^2$, hence $\E_\gamma\mathsf d^2\le5\delta/(1-5\delta)\le10\delta$.

Now $\KL(\gamma\|Q_1)=\int-\log L_1\,d\gamma$. On $\mathcal G$, $-\log L_1\le(1-L_1)+2(L_1-1)^2$, because $u-1-\log u\le2(u-1)^2$ for $u\ge1/2$. Since $\int(1-L_1)\,d\gamma=0$,
\[
\int_{\mathcal G}(1-L_1)\,d\gamma=-\int_{\mathcal G^c}(1-L_1)\,d\gamma\le\gamma(\mathcal G^c)^{1/2}\Bigl(\int(L_1-1)^2d\gamma\Bigr)^{1/2}\le\sqrt5\,\delta .
\]
On $\mathcal G^c$ use the Taylor bound, the Cauchy--Schwarz inequality and $\E_\gamma\mathsf d^2\le10\delta$. Altogether $\KL(\gamma\|Q_1)\le2\delta+\sqrt5\delta+5\delta\log2+2\sqrt{50}\,\delta+\frac{10}6\delta\le C_{11}\delta$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:hidden-upper}}{the hidden upper bound}}
Use the schedule law of \cref{sec:schedule}. Its number of rounds is at most $CM/h$. By \cref{lem:defect}, in the whitened coordinates $z=\Sigma^{-1/2}Y$ the output law is $Q_1=\E_\omega\Nor(0,I+A_\omega)$, and $\KL(P\|Q)=\KL(\gamma\|Q_1)$. By \eqref{eq:opnorm}, $\opn{2A_\omega}\le1/4$, so \cref{lem:secondmoment} applies to $Q_2=\E_\omega\Nor(0,I+2A_\omega)$:
\[
1+\chi^2(Q_2\|\gamma)=\E\det(I-4A_\omega A_\nu)^{-1/2},
\]
with $\omega,\nu$ independent. Let $\mathsf X=4A_\omega A_\nu$; then $\opn{\mathsf X}\le4\eta^2\le1/16$, and $-\log\det(I-\mathsf X)=\sum_{k\ge1}\tr(\mathsf X^k)/k$ with $|\tr(\mathsf X^k)|\le n\opn{\mathsf X}^k$. Hence $-\frac12\log\det(I-\mathsf X)\le2Z+n\opn{\mathsf X}^2\le2Z+16n\eta^4$ with $Z=\tr(A_\omega A_\nu)$. By \cref{lem:average,lem:concentration} and \eqref{eq:opnorm},
\[
\log\bigl(1+\chi^2(Q_2\|\gamma)\bigr)\le2\fro{\E A_\omega}^2+C_{10}\frac{nh^7}{m_*^4}+16C_5^4\frac{nh^4}{m_*^4}\le2C_8\frac n{M^3}+C\frac{nh^{7}(1+h)^{14/3}}{M^4}\le C\frac{n}{M^3},
\]
where we used \eqref{eq:mstar} and $M\ge n^{1/3}=b^{h/3}\ge h^{12}$ for $h\ge h_0$. If $K_1$ is large, then $n/M^3\le K_1^{-3}$ is small, so $\delta=\chi^2(Q_2\|\gamma)\le e^{Cn/M^3}-1\le2Cn/M^3\le1/10$. \Cref{lem:reverse} gives $\KL(P\|Q)\le C_{11}\delta\le Cn/M^3$. \qed

\section{Numerical experiments}\label{sec:numerics}

\emph{Purpose.} \Cref{thm:intro-hidden} is asymptotic and its constants are large. We computed the forward divergence of the output mixture of the schedule of \cref{sec:schedule} on binary trees ($b=2$) at $\theta^2=1/2$, with $h=11$ ($n=2048$) and $h=12$ ($n=4096$), for a range of $M$. For each $M$ we also computed the exact divergence of the individual schedules, which is the visible criterion for these schedules.

\emph{Method.} For a fixed schedule $\omega$, a Cholesky factorization of $\Sigma$ in schedule order gives the matrices $C_t$, the exact divergence $\KL(P\|Q_\omega)=\sum_t\mathcal T(B_t;R_{t-1})$, and the log density ratio $\ell_\omega(y)=\log(dQ_\omega/dP)(y)$ at any point. We drew $S$ target samples $Y_1,\dots,Y_S\sim P$ and $K$ independent schedules, and formed $\hat L(Y_s)=K^{-1}\sum_ke^{\ell_{\omega_k}(Y_s)}$, the density ratio of the empirical mixture $\hat Q_K$ of the $K$ schedules. Since $\int\hat L\,dP=1$,
\[
\KL(P\|\hat Q_K)=\int\bigl(\hat L-1-\log\hat L\bigr)\,dP ,
\]
and we estimate the right side by the sample mean over $Y_1,\dots,Y_S$. The integrand is nonnegative and of order $(\hat L-1)^2$, which removes the leading fluctuation. By convexity, $\E\KL(P\|\hat Q_K)\ge\KL(P\|Q)$, with a bias of order $1/K$; we removed it by a delete-a-group jackknife over $20$ groups of schedules, which also gives the error due to schedules; we combined it in quadrature with the standard error over the samples. We used $K=1200$, $S=2000$ for $h=11$ and $K=600$, $S=1000$ for $h=12$, with $14$ and $10$ values of $M$ between $10$ and $1000$. Here $B=16$, and for these small values of $M$ the block sizes $m_s$ are raised to at least $B$; for $h\ge h_0$ this holds automatically. All computations are in double precision with NumPy and SciPy.

\emph{What the theory predicts.} For the schedule of \cref{sec:schedule} with parameter $M$, the number of rounds satisfies $cM/h\le D\le CM/h$ when $K_1n^{1/3}\le M\le n$ (the lower bound comes from stage $0$ alone), so \cref{thm:hidden-lower,thm:hidden-upper} give $\KL(P\|Q)\asymp n/(D^3h^3)$, while \cref{thm:visible-lower} gives $\KL(P\|Q_\omega)\ge cn/(D^2h^3)$ for every schedule $\omega$. Thus, as $h\to\infty$, the slope of $\log\KL(P\|Q)$ against $\log D$ tends to $3$ and the slope for the single schedules is at most $2$. If the single schedules attain the order $n/(D^2h^3)$, as the staged schedules of \cref{sec:visible-upper} do, the ratio of the two divergences grows linearly in $D$. These are statements about $h\to\infty$; at $h\le12$ the schedule has only a few stages, and the block sizes are rounded to powers of $2$, so $D$ is a step function of $M$.

\emph{Results.} \Cref{tab:mixture} lists the estimates. The divergence of the mixture is smaller than the mean divergence of the individual schedules by a factor that grows from $7$ at $D=16$ to more than $600$ at $D=320$. We fitted $\log\KL$ against $\log D$ by weighted least squares, with weights $(\KL/\mathrm{se})^2$ and with standard errors multiplied by the square root of the reduced chi-square, because the points scatter around a power law: block sizes are powers of $2$, so $D$ and the divergence change in steps. Over $D\ge24$ the fitted slopes are
\begin{center}
\begin{tabular}{lcc}
\toprule
 & $h=11$ & $h=12$\\
\midrule
mixture, $\KL(P\|Q)$ & $3.47\pm0.12$ & $3.42\pm0.07$\\
single schedules, mean of $\KL(P\|Q_\omega)$ & $2.48\pm0.03$ & $2.45\pm0.05$\\
growth exponent of the ratio & $0.97\pm0.12$ & $0.96\pm0.09$\\
\bottomrule
\end{tabular}
\end{center}
At the largest depths the jackknife correction is large: at $D=320$ it is about $50\%$ of the estimate for $h=11$ and about $110\%$ for $h=12$. Keeping only the depths $D\ge24$ at which the correction is at most $25\%$ gives mixture slopes $3.35\pm0.12$ and $3.37\pm0.06$ and ratio exponents $0.85\pm0.12$ and $0.86\pm0.11$. Including the smallest depths ($D=16$, and $D=20$ for $h=11$) steepens all fits; for instance the mixture slopes become $3.90\pm0.18$ and $3.91\pm0.23$.

For comparison we computed the exact divergence of the deterministic staged schedule of \cref{sec:visible-upper} on binary trees at $\theta^2=1/2$ with $8\le h\le12$, for depths $2h\le D\le n/4$. The fitted slopes are $2.71\pm0.14$, $2.59\pm0.08$, $2.73\pm0.08$, $2.56\pm0.05$ and $2.53\pm0.04$ for $h=8,\dots,12$ (ordinary least squares), and at $h=12$ the normalized value $\KL\cdot D^2h^3/n$ falls from between $20$ and $27$ at the smallest depths to $3.4$ at $D=941$.

\begin{table}[t]
\small
\caption{Hidden random schedules of \cref{sec:schedule} on binary trees at $\theta^2=1/2$. $\KL_{\mathrm{comp}}$ is the mean over schedules of the exact divergence $\KL(P\|Q_\omega)$; $\KL_{\mathrm{mix}}$ is the jackknife estimate of $\KL(P\|Q)$ with standard error se; ratio is $\KL_{\mathrm{comp}}/\KL_{\mathrm{mix}}$.}\label{tab:mixture}
\begin{tabular}{rrcccrrr}
\toprule
$h$ & $D$ & $\KL_{\mathrm{comp}}$ & $\KL_{\mathrm{mix}}$ & se & ratio & $\KL_{\mathrm{comp}}\frac{D^2h^3}{n}$ & $\KL_{\mathrm{mix}}\frac{D^3h^3}{n}$\\
\midrule
11 & 16 & $1.62\cdot10^{-1}$ & $2.29\cdot10^{-2}$ & $8.0\cdot10^{-4}$ & 7 & 26.9 & 61.0 \\
11 & 20 & $5.22\cdot10^{-2}$ & $3.32\cdot10^{-3}$ & $1.3\cdot10^{-4}$ & 16 & 13.6 & 17.2 \\
11 & 24 & $3.51\cdot10^{-2}$ & $1.13\cdot10^{-3}$ & $4.5\cdot10^{-5}$ & 31 & 13.1 & 10.2 \\
11 & 32 & $1.25\cdot10^{-2}$ & $3.60\cdot10^{-4}$ & $1.7\cdot10^{-5}$ & 35 & 8.3 & 7.7 \\
11 & 40 & $8.64\cdot10^{-3}$ & $1.09\cdot10^{-4}$ & $5.5\cdot10^{-6}$ & 79 & 9.0 & 4.5 \\
11 & 56 & $3.49\cdot10^{-3}$ & $6.35\cdot10^{-5}$ & $3.3\cdot10^{-6}$ & 55 & 7.1 & 7.2 \\
11 & 64 & $2.34\cdot10^{-3}$ & $3.68\cdot10^{-5}$ & $1.9\cdot10^{-6}$ & 64 & 6.2 & 6.3 \\
11 & 80 & $1.48\cdot10^{-3}$ & $9.29\cdot10^{-6}$ & $5.6\cdot10^{-7}$ & 160 & 6.2 & 3.1 \\
11 & 112 & $6.77\cdot10^{-4}$ & $6.02\cdot10^{-6}$ & $3.6\cdot10^{-7}$ & 112 & 5.5 & 5.5 \\
11 & 128 & $4.54\cdot10^{-4}$ & $3.68\cdot10^{-6}$ & $2.3\cdot10^{-7}$ & 123 & 4.8 & 5.0 \\
11 & 160 & $2.63\cdot10^{-4}$ & $8.50\cdot10^{-7}$ & $6.3\cdot10^{-8}$ & 309 & 4.4 & 2.3 \\
11 & 224 & $1.30\cdot10^{-4}$ & $5.99\cdot10^{-7}$ & $4.3\cdot10^{-8}$ & 216 & 4.2 & 4.4 \\
11 & 256 & $8.62\cdot10^{-5}$ & $3.80\cdot10^{-7}$ & $2.8\cdot10^{-8}$ & 227 & 3.7 & 4.1 \\
11 & 320 & $4.53\cdot10^{-5}$ & $7.25\cdot10^{-8}$ & $6.0\cdot10^{-9}$ & 625 & 3.0 & 1.5 \\
\midrule
12 & 16 & $3.24\cdot10^{-1}$ & $4.48\cdot10^{-2}$ & $2.0\cdot10^{-3}$ & 7 & 34.9 & 77.4 \\
12 & 24 & $7.03\cdot10^{-2}$ & $2.24\cdot10^{-3}$ & $1.2\cdot10^{-4}$ & 31 & 17.1 & 13.1 \\
12 & 32 & $2.50\cdot10^{-2}$ & $7.23\cdot10^{-4}$ & $4.1\cdot10^{-5}$ & 35 & 10.8 & 10.0 \\
12 & 48 & $1.24\cdot10^{-2}$ & $1.94\cdot10^{-4}$ & $1.2\cdot10^{-5}$ & 64 & 12.0 & 9.0 \\
12 & 64 & $4.74\cdot10^{-3}$ & $7.74\cdot10^{-5}$ & $5.0\cdot10^{-6}$ & 61 & 8.2 & 8.6 \\
12 & 96 & $2.29\cdot10^{-3}$ & $1.90\cdot10^{-5}$ & $1.7\cdot10^{-6}$ & 120 & 8.9 & 7.1 \\
12 & 128 & $9.38\cdot10^{-4}$ & $7.97\cdot10^{-6}$ & $6.7\cdot10^{-7}$ & 118 & 6.5 & 7.0 \\
12 & 192 & $4.34\cdot10^{-4}$ & $1.75\cdot10^{-6}$ & $1.9\cdot10^{-7}$ & 248 & 6.8 & 5.2 \\
12 & 256 & $1.88\cdot10^{-4}$ & $8.44\cdot10^{-7}$ & $8.4\cdot10^{-8}$ & 223 & 5.2 & 6.0 \\
12 & 320 & $1.00\cdot10^{-4}$ & $1.51\cdot10^{-7}$ & $2.2\cdot10^{-8}$ & 664 & 4.3 & 2.1 \\
\bottomrule
\end{tabular}
\end{table}

\emph{Interpretation.} At these sizes neither divergence follows its asymptotic power law. The fitted slopes exceed the limiting values $3$ and $2$ by about $0.4$ to $0.5$, which is more than the stated errors, and the normalized columns of \cref{tab:mixture} still decrease. The deterministic schedules show a similar excess. The excess is common to the mixture and to its components, and the ratio of the two grows with an exponent close to $1$, the value expected when the single schedules attain the visible order. The experiments therefore support a gain of one power of $D$ from hiding the schedule, but they do not by themselves confirm the exponent $1/3$: with $h\le12$ and $16\le D\le320$, logarithmic factors and the rounding of block sizes are still large. The errors are statistical. They do not account for the systematic departure from a power law, which the inflation by the reduced chi-square captures only in part, and the restricted fits show that the result depends on the range of depths by about $0.1$.

\emph{Software.} The scripts are in the supplement and run in Python with NumPy and SciPy. The supplement also contains exact rational checks of the identities in \cref{lem:path}(a), \cref{lem:roots}, the telescoping identity in the proof of \cref{thm:hidden-lower}, and the determinant identity of \cref{lem:secondmoment}, as well as a numerical check that the constant in \cref{lem:path}(b) stays bounded for $6\le h\le11$.

\section{Discussion}\label{sec:discussion}

\emph{What the results say.} On the critical Gaussian tree, hiding a random schedule from the user lowers the optimal number of rounds from order $\sqrt{n/\varepsilon}/h^{3/2}$ to order $(n/\varepsilon)^{1/3}/h$. A seed that is revealed with the output, or a divergence averaged over seeds, brings back the larger order. The schedule that attains the smaller order knows the tree.

\emph{Limitations.} The target is Gaussian, the conditionals are exact, the tree and the band are known, accuracy is measured by forward divergence, and only rounds are counted. The upper bound for hidden schedules requires exact conditionals; we do not know how it degrades with learned conditionals, while the visible lower bound allows them. The constants are large and the simulations of \cref{sec:numerics} are far from the asymptotic regime. The hidden schedule uses $O(n\log n)$ random bits; we do not determine how much randomness is needed.

\emph{Open problems.}
\begin{enumerate}
\item The binary symmetric broadcast tree at criticality with hidden schedules. The martingale of the lower bound uses that posterior means are linear in the observations and that the increments are conditionally Gaussian; neither holds for signs.
\item Hidden schedules below and above the threshold. Wen, Liang and Lu determine the visible exponent $\log b/(4\log(1/\theta))$ below the threshold \cite[Theorem~7(i)]{WenLiangLu26}. Does hiding the schedule lower it, and by how much?
\item Uniformly random orders. What is the divergence of the mixture over uniformly random batch assignments with optimized batch sizes?
\item Learned conditionals and unknown layouts for hidden schedules.
\item The amount of hidden randomness needed to reach a given depth.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{masked-decoding-depth}

@misc{WenLiangLu26,
  author       = {Wen, Chuling and Liang, Weijie and Lu, Jian},
  title        = {The Price of Not Planning: Parallel Sampling Depth Peaks at the Reconstruction Threshold},
  year         = {2026},
  howpublished = {Preprint, arXiv:2611.21285v1},
  note         = {\url{https://arxiv.org/abs/2611.21285}}
}

@misc{WenLiangLuLin26,
  author       = {Wen, Chuling and Liang, Weijie and Lu, Jian and Lin, Zhouchen},
  title        = {Serial Depth of Adaptive Parallel Sampling: Lower Bounds and Schedules for Masked Diffusion Models},
  year         = {2026},
  howpublished = {Preprint, arXiv:2608.25505v2},
  note         = {\url{https://arxiv.org/abs/2608.25505}}
}

@misc{Wu26,
  author       = {Wu, Tianyi},
  title        = {{KL} Before and After Mixing: A Round-Complexity Separation in Parallel Sampling},
  year         = {2026},
  howpublished = {Preprint, arXiv:2610.13924v1},
  note         = {\url{https://arxiv.org/abs/2610.13924}}
}

@misc{LiJinWei26,
  author       = {Li, Da and Jin, Bo and Wei, Xiaopeng},
  title        = {Randomization Beyond Deterministic Adaptivity in Parallel Sampling},
  year         = {2026},
  howpublished = {Preprint, arXiv:2610.03335v2},
  note         = {\url{https://arxiv.org/abs/2610.03335}}
}

@misc{WuCai26,
  author       = {Wu, Jingda and Cai, Changxiao},
  title        = {Transformer-Based Masked Diffusion Models Provably Learn Distributions with Latent Structure},
  year         = {2026},
  howpublished = {Preprint, arXiv:2610.12544v1},
  note         = {\url{https://arxiv.org/abs/2610.12544}}
}

@misc{ChenCongLi25,
  author       = {Chen, Sitan and Cong, Kevin and Li, Jerry},
  title        = {Optimal Inference Schedules for Masked Diffusion Models},
  year         = {2025},
  howpublished = {Preprint, arXiv:2511.04647v2},
  note         = {\url{https://arxiv.org/abs/2511.04647}}
}

@misc{LavenantZanella25,
  author       = {Lavenant, Hugo and Zanella, Giacomo},
  title        = {Error Bounds and Optimal Schedules for Masked Diffusions with Factorized Approximations},
  year         = {2025},
  howpublished = {Preprint, arXiv:2510.25544v3},
  note         = {\url{https://arxiv.org/abs/2510.25544}}
}

@misc{BenHamuGSNK25,
  author       = {Ben-Hamu, Heli and Gat, Itai and Severo, Daniel and Nolte, Niklas and Karrer, Brian},
  title        = {Accelerated Sampling from Masked Diffusion Models via Entropy Bounded Unmasking},
  year         = {2025},
  howpublished = {Preprint, arXiv:2505.24857},
  note         = {\url{https://arxiv.org/abs/2505.24857}}
}

@misc{AustinJHTB21,
  author       = {Austin, Jacob and Johnson, Daniel D. and Ho, Jonathan and Tarlow, Daniel and van den Berg, Rianne},
  title        = {Structured Denoising Diffusion Models in Discrete State-Spaces},
  year         = {2021},
  howpublished = {Preprint, arXiv:2107.03006},
  note         = {\url{https://arxiv.org/abs/2107.03006}}
}

@misc{AnariGaoRubinstein24,
  author       = {Anari, Nima and Gao, Ruiquan and Rubinstein, Aviad},
  title        = {Parallel Sampling via Counting},
  year         = {2024},
  howpublished = {Preprint, arXiv:2408.09442},
  note         = {\url{https://arxiv.org/abs/2408.09442}}
}

@article{CaiMaWu15,
  author  = {Cai, Tony and Ma, Zongming and Wu, Yihong},
  title   = {Optimal estimation and rank detection for sparse spiked covariance matrices},
  journal = {Probab. Theory Related Fields},
  volume  = {161},
  number  = {3-4},
  pages   = {781--815},
  year    = {2015},
  doi     = {10.1007/s00440-014-0562-z},
  note    = {arXiv:1305.3235}
}

@article{RobbinsSiegmund70,
  author  = {Robbins, Herbert and Siegmund, David},
  title   = {Boundary crossing probabilities for the {W}iener process and sample sums},
  journal = {Ann. Math. Statist.},
  volume  = {41},
  number  = {5},
  pages   = {1410--1429},
  year    = {1970},
  doi     = {10.1214/aoms/1177696787}
}

@article{delaPenaKlassLai07,
  author  = {de la Pe{\~n}a, Victor H. and Klass, Michael J. and Lai, Tze Leung},
  title   = {Pseudo-maximization and self-normalized processes},
  journal = {Probab. Surv.},
  volume  = {4},
  pages   = {172--192},
  year    = {2007},
  doi     = {10.1214/07-PS119}
}

@misc{AbbasiYadkoriPS11,
  author       = {Abbasi-Yadkori, Yasin and P{\'a}l, D{\'a}vid and Szepesv{\'a}ri, Csaba},
  title        = {Online Least Squares Estimation with Self-Normalized Processes: An Application to Bandit Problems},
  year         = {2011},
  howpublished = {Preprint, arXiv:1102.2670},
  note         = {\url{https://arxiv.org/abs/1102.2670}}
}

@article{KestenStigum66,
  author  = {Kesten, H. and Stigum, B. P.},
  title   = {Additional limit theorems for indecomposable multidimensional {G}alton--{W}atson processes},
  journal = {Ann. Math. Statist.},
  volume  = {37},
  number  = {6},
  pages   = {1463--1481},
  year    = {1966},
  doi     = {10.1214/aoms/1177699139}
}

@article{EvansKPS00,
  author  = {Evans, William and Kenyon, Claire and Peres, Yuval and Schulman, Leonard J.},
  title   = {Broadcasting on trees and the {I}sing model},
  journal = {Ann. Appl. Probab.},
  volume  = {10},
  number  = {2},
  pages   = {410--433},
  year    = {2000},
  doi     = {10.1214/aoap/1019487349}
}

@article{DonskerVaradhan75,
  author  = {Donsker, M. D. and Varadhan, S. R. S.},
  title   = {Asymptotic evaluation of certain {M}arkov process expectations for large time. {I}},
  journal = {Comm. Pure Appl. Math.},
  volume  = {28},
  number  = {1},
  pages   = {1--47},
  year    = {1975},
  doi     = {10.1002/cpa.3160280102}
}

@article{Hoeffding63,
  author  = {Hoeffding, Wassily},
  title   = {Probability inequalities for sums of bounded random variables},
  journal = {J. Amer. Statist. Assoc.},
  volume  = {58},
  number  = {301},
  pages   = {13--30},
  year    = {1963},
  doi     = {10.1080/01621459.1963.10500830}
}

@article{Azuma67,
  author  = {Azuma, Kazuoki},
  title   = {Weighted sums of certain dependent random variables},
  journal = {T\^ohoku Math. J. (2)},
  volume  = {19},
  number  = {3},
  pages   = {357--367},
  year    = {1967},
  doi     = {10.2748/tmj/1178243286}
}

@incollection{McDiarmid89,
  author    = {McDiarmid, Colin},
  title     = {On the method of bounded differences},
  booktitle = {Surveys in Combinatorics, 1989},
  publisher = {Cambridge Univ. Press},
  address   = {Cambridge},
  pages     = {148--188},
  year      = {1989},
  doi       = {10.1017/CBO9781107359949.008}
}

@article{Chernoff81,
  author  = {Chernoff, Herman},
  title   = {A note on an inequality involving the normal distribution},
  journal = {Ann. Probab.},
  volume  = {9},
  number  = {3},
  pages   = {533--535},
  year    = {1981},
  doi     = {10.1214/aop/1176994428}
}

\end{document}